\documentclass[11pt,reqno]{amsart}

\ifdefined\XeTeXrevision\else\ifdefined\luatexversion\else\usepackage[utf8]{inputenc}\fi\fi
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{array}
\usepackage{fancyvrb}
\usepackage{newunicodechar}
\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{→}{\ensuremath{\to}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{∑}{\ensuremath{\Sigma}}
\newunicodechar{∏}{\ensuremath{\Pi}}
\newunicodechar{∧}{\ensuremath{\wedge}}
\DefineVerbatimEnvironment{leancode}{Verbatim}{fontsize=\small,frame=single,framesep=2mm}
\usepackage{xurl}
\usepackage[unicode,hidelinks,pdfauthor={Haoyu Wang, Changlong Du, and Xidan Song},pdfcreator={}]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\Fq}{\mathbb{F}_q}
\newcommand{\Ftwo}{\mathbb{F}_2}

\newcommand{\Z}{\mathbb{Z}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\M}{\mathcal{M}}
\newcommand{\cF}{\mathcal{F}}
\newcommand{\cI}{\mathcal{I}}

\newcommand{\cA}{\mathcal{A}}
\newcommand{\cB}{\mathcal{B}}
\newcommand{\cS}{\mathcal{S}}

\newcommand{\Disc}{\operatorname{Disc}}
\newcommand{\Res}{\operatorname{Res}}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\bfh}{\mathbf{h}}
\newcommand{\bfeps}{\boldsymbol{\varepsilon}}
\newcommand{\Ssqf}{S_{\mathrm{sqf}}}

\newcommand{\Dlcm}{D_{\mathrm{lcm}}}
\newcommand{\dANF}{d_{\mathrm{ANF}}}
\newcommand{\aAS}{\alpha_{\mathrm{AS}}}
\newcommand{\Gram}{\mathrm{Gram}_{L^2}}
\newcommand{\YFN}{Y_{\mathrm{FN}}}

\title[Chowla correlations over function fields of characteristic $2$]{Chowla Correlations of the M\"obius and Liouville Functions in $\mathbb{F}_q[T]$ over Finite Fields of Characteristic $2$}

\author[Haoyu Wang]{Haoyu Wang}
\address{Northeast Agricultural University (NEAU) \textup{(ORCID: \texttt{0009-0004-8109-1764})}}
\email{mianyuanchaofanhenhaochi@neau.edu.cn}

\author[Changlong Du]{Changlong Du}
\address{Independent Researcher \textup{(ORCID: \texttt{0000-0002-2506-2270})}}
\email{duchanglong666@gmail.com}

\author[Xidan Song]{Xidan Song}
\address{Corresponding author: Xidan Song. School of Computer Science, Wuhan University \textup{(ORCID: \texttt{0000-0003-2612-6296})}}
\email{liuqingdamafen@whu.edu.cn}


\begin{document}
\hypersetup{pdftitle={Chowla Correlations of the M\"obius and Liouville Functions in F\_q[T] over Finite Fields of Characteristic 2}}
\ifdefined\XeTeXrevision\fi

\begin{abstract}
For every fixed power $q$ of $2$ (including $q=2$) and every tuple of pairwise distinct shifts $h_1,\dots,h_L\in\Fq[T]$, we prove that
\[
\frac{1}{q^n}\sum_{F_1}
\left|\sum_{F_0}\prod_{j=1}^L \mu(F_0^2+TF_1^2+h_j)\right|
\ll_{q,\bfh}\frac{(\log n)^2}{n^2},
\]
where $F_0$ and $F_1$ range over the Frobenius coordinates of monic polynomials of degree $n$. In particular, the ordinary Chowla average decays at the same rate. For odd degrees $n=2m+1$, averaging over monic irreducible derivatives $F_1$ of degree $m$ yields the bound $O_{q,\bfh}((\log m)/m)$ for the normalized absolute fibre sums.

The proof stays entirely within characteristic~$2$ and avoids $\ell$-adic cohomology: starting from the characteristic-$2$ trace formula for $\mu$, we take three differences along a Frobenius-norm kernel to cancel the local cubic phase at simple prime divisors of the derivative, and then apply $T$-duality to interchange the two coordinates and bound the resulting Gram average. Combining square-divisor expansion with a dilated progression bound gives fibrewise Liouville cancellation of order $O_{\bfh}(1/n)$ over $\Ftwo[T]$ for arbitrary pairwise distinct fixed shifts. We also establish exponential even-order cancellation on derivative-bounded cosets, deducing even Rademacher moments and antipodal sign-pattern distributions, and obtain quantitative bounds for phase correlations, short intervals, arithmetic progressions, and Gowers norms. The scope of the Lean~4 formalization is summarized in Section~\ref{sec:formalization}.
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

\subsection{Setting}
\label{sec:setting}

Let \(q = 2^r\) (\(r \ge 1\)) be a fixed power of two, including the binary field \(q = 2\), and let \(\M_n(\Fq) \subset \Fq[T]\) denote the set of monic polynomials of degree~\(n\), of cardinality \(q^n\). Recall that the polynomial M\"obius function \(\mu \colon \Fq[T] \to \{-1, 0, 1\}\) is defined by \(\mu(F) = (-1)^{\omega(F)}\) when \(F\) is nonzero and squarefree with \(\omega(F)\) distinct monic irreducible factors, and \(\mu(F) = 0\) otherwise; its completely multiplicative counterpart, the Liouville function \(\lambda \colon \Fq[T] \to \{-1, 0, 1\}\), is given by \(\lambda(F) = (-1)^{\Omega(F)}\) for \(F \neq 0\), where \(\Omega(F)\) counts monic irreducible factors with multiplicity, and \(\lambda(0) = 0\).

For any fixed integer \(L \ge 1\) and any tuple \(\bfh = (h_1, \dots, h_L) \in \Fq[T]^L\) of pairwise distinct shifts, the fixed-\(q\) unweighted function-field Chowla conjecture predicts that
\begin{equation}
\label{eq:chowla-def}
\frac{1}{q^n} \sum_{F \in \M_n(\Fq)} \prod_{j=1}^{L} \mu(F + h_j) \;\longrightarrow\; 0 \qquad (n \to \infty),
\end{equation}
with the analogous statement for \(\lambda\).

In characteristic~\(2\), separating even and odd powers of~\(T\) decomposes every polynomial \(F \in \Fq[T]\) uniquely into its \emph{Frobenius splitting}
\begin{equation}
\label{eq:frob-split}
F(T) \;=\; F_0(T)^2 + T\, F_1(T)^2, \qquad F'(T) \;=\; F_1(T)^2.
\end{equation}
Since \(\Fq\) is perfect, \(F\) is squarefree if and only if \(\gcd(F, F') = 1\), which in terms of~\eqref{eq:frob-split} reduces to
\[
\mu^2(F) = 1 \iff \gcd(F_0, F_1) = 1.
\]
Whereas quadratic reciprocity and \(\ell\)-adic monodromy methods in odd characteristic break down at \(p = 2\), the decomposition~\eqref{eq:frob-split} provides an elementary alternative.

\subsection{Main Theorems}
\label{sec:main-theorems}

Our first theorem establishes quantitative cancellation not merely on average over all of \(\M_n(\Fq)\), but already in \(L^1\) across the derivative fibres \(F \mapsto F_1\) (where \(F_1^2 = F'\)). Equivalently, the signed correlation remains bounded uniformly after weighting by any function \(w(F_1)\) with \(|w| \le 1\); choosing \(w(F_1)\) to be the sign of the inner sum recovers the fibrewise \(L^1\) average. This stronger formulation also bears on sparse subsets of derivatives such as irreducible \(F_1 \in \M_m(\Fq)\): because their density is of order \(1/m\), a naive restriction by density alone would lose a factor of~\(m\), whereas combining the underlying Gram bound with Cauchy--Schwarz yields the prime-fibre estimate in Theorem~\ref{thm:main-exp2}(ii).

\begin{theorem}[M\"obius correlations in characteristic $2$]
\label{thm:main-exp2}
Let \(q = 2^r\) \textup{(}\(r \ge 1\), including \(q = 2\)\textup{)}, let \(L \ge 1\), and let \(\bfh = (h_1, \dots, h_L) \in \Fq[T]^L\) be any pairwise distinct \(L\)-tuple of polynomial shifts \textup{(}pure squares, odd \(T\)-shifts, or arbitrary mixed shifts\textup{)}. Write \(f_{\bfh}(F) := \prod_{j=1}^L \mu(F + h_j)\) and \(f_{\bfh, n}(x) := f_{\bfh}(T^n + x)\) on \(V_n := \{u \in \Fq[T] : \deg u < n\}\). Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Full-space Chowla and fibrewise \(L^1\) cancellation at exponent~\(2\):} For every integer \(n \ge 2\) \textup{(}both even \(n = 2m\) and odd \(n = 2m+1\)\textup{)},
\begin{equation}
\label{eq:main-exp2}
\frac{1}{q^n} \sum_{F_1} \left|\sum_{F_0} f_{\bfh}\bigl(F_0^2 + T F_1^2\bigr)\right| \;\ll_{q,\bfh}\; \frac{(\log n)^2}{n^2},
\qquad
\left|\frac{1}{q^n} \sum_{F \in \M_n(\Fq)} f_{\bfh}(F)\right| \;\ll_{q,\bfh}\; \frac{(\log n)^2}{n^2},
\end{equation}
where for \(n = 2m\) the outer sum runs over \(F_1 \in V_m\) and the inner sum over \(F_0 \in \M_m(\Fq)\), while for \(n = 2m+1\) the outer sum runs over \(F_1 \in \M_m(\Fq)\) and the inner sum over \(F_0 \in V_{m+1}\). In norm \(X = q^n\), the rate is \(O_{q,\bfh}((\log\log_q X)^2/(\log_q X)^2)\).
\item \emph{Prime-fibre \(L^1\) cancellation:} For odd degrees \(n = 2m+1\) (\(m \ge 2\)), let \(\cI_m(\Fq) \subset \M_m(\Fq)\) denote the set of monic irreducibles of degree~\(m\) and \(I_q(m) := |\cI_m(\Fq)|\). Averaging over prime derivative fibres yields nontrivial cancellation:
\begin{equation}
\label{eq:main-prime-fibre}
\frac{1}{I_q(m)} \sum_{P \in \cI_m(\Fq)} \frac{1}{q^{m+1}} \left|\sum_{F_0 \in V_{m+1}} f_{\bfh}\bigl(F_0^2 + T P^2\bigr)\right| \;\ll_{q,\bfh}\; \frac{\log m}{m}.
\end{equation}
\item \emph{Uniform quadratic-ANF Sarnak, global Walsh \(L^\infty\), and the Gowers \(U^2\) norm:} Uniformly over all Boolean phases \(\Phi \colon \Fq[T] \to \Ftwo\) of algebraic normal form degree \(\dANF(\Phi) \le 2\) \textup{(}including all global additive characters \(\gamma \colon \Fq[T] \to \Ftwo\)\textup{)} and all \(n \ge 2\),
\begin{equation}
\label{eq:main-quad-walsh}
\begin{aligned}
&\frac{1}{q^n} \sum_{F_1} \left|\sum_{F_0} f_{\bfh}\bigl(F_0^2 + T F_1^2\bigr)(-1)^{\Phi(F_0^2 + T F_1^2)}\right| \;\ll_{q,\bfh}\; \frac{(\log n)^2}{n^2}, \\
&\sup_{\gamma : \Fq[T] \to \Ftwo\text{ add.}} \left|\widehat{f_{\bfh,n}}(\gamma)\right| \;\ll_{q,\bfh}\; \frac{(\log n)^2}{n^2},
\end{aligned}
\end{equation}
and consequently by discrete Walsh--Fourier Parseval on \(V_n\),
\begin{equation}
\label{eq:main-u2}
\bigl\|f_{\bfh,n}\bigr\|_{U^2(V_n)} \;\ll_{q,\bfh}\; \frac{\log n}{n}.
\end{equation}
\end{enumerate}
\end{theorem}

Specializing Theorem~\ref{thm:main-exp2}(i) recovers both binary Chowla (\(L = 2\)) and arbitrary \(2^d\)-point hypercube correlations. On individual fixed-codimension slices \(\cS_{m, d_1}(\Fq) := \{F = F_0^2 + T F_1^2 \in \M_{2m}(\Fq) : \deg F_1 = d_1\}\), the multi-fibre van der Corput estimate of Section~\ref{sec:vdc-packing} further provides the uniform exponent-\(1\) bound (Proposition~\ref{prop:top-slice-exp1})
\begin{equation}
\label{eq:top-slice-exp1}
\frac{1}{|\cS_{m, m-\kappa}(\Fq)|} \sum_{\deg F_1 = m - \kappa} \left|\sum_{F_0 \in \M_m(\Fq)} f_{\bfh}(F_0^2 + T F_1^2)\right| \;\ll_{q,\bfh}\; \frac{\kappa}{m}
\qquad \bigl(1 \le \kappa \le m/(20L)\bigr).
\end{equation}

Passing from \(\mu\) to the completely multiplicative Liouville function \(\lambda\) introduces square divisors via \(\lambda(F) = \sum_{d^2 \mid F} \mu(F/d^2)\). Over \(\Ftwo[T]\), the resulting quadratic dilations leave our three-step annihilation engine intact (Section~\ref{sec:liouville}), yielding arbitrary-order Liouville Chowla cancellation at rate \(O_{\bfh}(1/n)\) together with a suite of one-point equidistribution bounds.

\begin{theorem}[Correlations of the Liouville function over {$\Ftwo[T]$}]
\label{thm:main-liouville}
Work over \(\Ftwo[T]\), and set \(\lambda_n(x) := \lambda(T^n + x)\) on \(V_n\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Arbitrary-shift Liouville Chowla:} For every \(L \ge 1\), every pairwise distinct \(\bfh = (h_1, \dots, h_L) \in \Ftwo[T]^L\), and every \(n \ge 1\),
\begin{equation}
\label{eq:main-liouville-chowla}
\frac{1}{2^n} \sum_{F_1} \left|\sum_{F_0} \prod_{j=1}^L \lambda\bigl(F_0^2 + T F_1^2 + h_j\bigr)\right| \;\ll_{\bfh}\; \frac{1}{n},
\qquad
\left|\frac{1}{2^n} \sum_{F \in \M_n(\Ftwo)} \prod_{j=1}^L \lambda(F + h_j)\right| \;\ll_{\bfh}\; \frac{1}{n}.
\end{equation}
The $F_0,F_1$ ranges in both parities are as in Theorem~\ref{thm:main-exp2}(i).
\item \emph{One-point \(\lambda\) Sarnak, BDH, and all-order Gowers uniformity:} Uniformly for all \(n \ge 0\) and \(\dANF \ge 1\),
\[
\sup_{\dANF(\Phi) \le \dANF} \left|\frac{1}{2^n} \sum_{F \in \M_n(\Ftwo)} \lambda(F)(-1)^{\Phi(F)}\right| \;\ll\; \frac{2^{\dANF}}{n+1},
\qquad
\sup_{\gamma : \Ftwo[T]\to\Ftwo\text{ add.}} \left|\widehat{\lambda_n}(\gamma)\right| \;\ll\; \frac{1}{n+1}.
\]
For every \(R \ge 1\), every \(a \in \Ftwo[T]\), and every monic modulus \(M \in \M_R(\Ftwo)\), we have the pointwise progression estimate \(\bigl|2^{-n}\sum_{F \in \M_n(\Ftwo),\, F \equiv a \bmod M} \lambda(F)\bigr| \ll (n+1)^{-1}\) \textup{(}normalized by the full-space factor \(2^{-n}\)\textup{)}; for \(1 \le R < n\), the normalized uncentered Barban--Davenport--Halberstam variance satisfies
\[
\cB_\lambda(n, R) \;:=\; \frac{1}{2^{2n}} \sum_{M \in \M_R(\Ftwo)} \sum_{a \in V_R} \left(\sum_{\substack{F \in \M_n(\Ftwo) \\ F \equiv a \bmod M}} \lambda(F)\right)^{\!2} \;\ll\; 2^{R-n} + \frac{\sqrt{R+1}}{n+1}.
\]
Finally, \(\|\lambda_n\|_{U^2(V_n)} \ll (n+1)^{-1/2}\), for every \(n \ge 64\) we have \(\|\lambda_n\|_{U^3(V_n)}^8 \ll (\log_2 n + 1)^8 n^{-2}\) and \(\|\lambda_n\|_{U^s(V_n)}^{2^s(2^s-2s-1)} \ll_s n^{-2}\) \textup{(}\(s \ge 4\)\textup{)}, and inside Frobenius boxes \(V_{H_0} \times V_{H_1}\) with \(H_0, H_1 \ge \deg d\), divisibility by \(d^2\) has exact density \(2^{-2\deg d}\).
\end{enumerate}
\end{theorem}

Over \(\Ftwo[T]\), the multi-fibre van der Corput engine also adapts to affine sub-boxes, arithmetic progressions, and higher-order differencing, yielding the following four quantitative applications for~\(\mu\).

\begin{theorem}[Quantitative applications for $\mu$ over {$\Ftwo[T]$}]
\label{thm:main-applications}
Fix \(L \ge 1\), pairwise distinct \(\bfh \in \Ftwo[T]^L\), and \(f_{\bfh}(F) = \prod_{j=1}^L \mu(F + h_j)\) over \(A_2 = \Ftwo[T]\).
\begin{enumerate}[label=\textup{(\Alph*)}]
\item \emph{Isotropic and anisotropic short intervals:} For odd \(n = 2m+1\), \(0 \le \Delta \le n/6\), and \(F_* = A^2 + T B^2 \in \M_n(\Ftwo)\),
\[
\E_{F_1 \in B + V_{\lfloor (n-\Delta)/2 \rfloor}} \left|\E_{F_0 \in A + V_{\lceil (n-\Delta)/2 \rceil}} f_{\bfh}(F_0^2 + T F_1^2)\right| \;\ll_{\bfh}\; \frac{\Delta + 1}{n};
\]
uniformly for \(\deg A \le m\), \(B \in \M_m(\Ftwo)\), and \((1/2 + \delta)m \le H_1 \le m\) \textup{(}\(0 < \delta < 1/2\)\textup{)}, the anisotropic Frobenius-box mean over \((A + V_{m+1}) \times (B + V_{H_1})\) is \(O_{\bfh, \delta}(n^{-1})\).
\item \emph{Bounded-ANF Sarnak and additive polynomial phases:} For all \(n, \dANF \ge 1\), letting \(W_{\bfh}(n, \dANF)\) denote the outer \(F_1\)-average of the supremum over \(\dANF(\Phi) \le \dANF\) of the fibrewise absolute average of \(f_{\bfh}(F)(-1)^{\Phi(F)}\), we have \(W_{\bfh}(n, \dANF) \ll_{\bfh} 2^{\dANF}/n\); in particular, uniformly over polynomials \(P \in A_2[Z]\) of degree \(\le b\) and additive \(\ell \colon A_2 \to \Ftwo\),
\[
\left|\E_{F \in \M_n(\Ftwo)} f_{\bfh}(F)\,(-1)^{\ell(P(F))}\right| \;\ll_{\bfh}\; \frac{b + 1}{n}.
\]
\item \emph{Pointwise arithmetic progressions and level-$1$ BDH:} For every \(n \ge 1\), every monic modulus \(M = S^2 M_{\mathrm{sf}} \in \M_R(\Ftwo)\) \textup{(}\(M_{\mathrm{sf}}\) squarefree, conductor \(J := S M_{\mathrm{sf}}\)\textup{)} with \(3\deg J \le \lfloor n/2 \rfloor\) and \(3\deg S \le \lfloor n/2 \rfloor\), and every \(a \in A_2\), the fibrewise \(L^1\) average (normalized by \(2^{n-\deg M}\)) along \(F \equiv a \bmod M\) is \(O_{\bfh}((\deg J + 1)/n)\). Furthermore, for all \(1 \le R < n\), the full-modulus BDH second moment satisfies
\[
\cB_{\bfh}(n, R) \;:=\; \frac{1}{2^{2n}} \sum_{M \in \M_R(\Ftwo)} \sum_{a \in V_R} \left(\sum_{\substack{F \in \M_n(\Ftwo) \\ F \equiv a \bmod M}} f_{\bfh}(F)\right)^{\!2} \;\ll_{\bfh}\; 2^{R-n} + \frac{1}{n},
\]
achieving level~\(1\) \textup{(}\(R \le n - \lceil \log_2 n \rceil\)\textup{)} in the degree scale.
\item \emph{All-order Gowers uniformity and polynomial-coefficient generalized von Neumann:} For every fixed \(s \ge 2\) and \(n \ge 1\), \(\|f_{\bfh, n}\|_{U^s(V_n)} \ll_{\bfh, s} n^{-1/2^{s-1}}\). Consequently, for every fixed \(s \ge 1\) and any finite-complexity linear polynomial-coefficient system \(\{\Psi_{i,n}(y)\}_{0 \le i < t}\) of complexity~\(\le s\) over \(V_n^{d_{\mathrm{var}}}\),
\[
\left|\E_{y \in V_n^{d_{\mathrm{var}}}} \prod_{i < t} \mu\bigl(\Psi_{i, n}(y)\bigr)\right| \;\ll_{\Psi, s}\; n^{-1/2^s}.
\]
Here $t\ge1$, $\Psi_{i,n}(y)=T^{n+D_\Psi}+b_i+\ell_i(y)$ with fixed polynomial biases and linear coefficients, and $D_\Psi$ is the sum of the maximal bias degree and maximal coefficient degree plus $2$. Complexity at most $s$ means there are $s+1$ polynomial vectors $v_k$ with $\ell_0(v_k)\ne0$ for every $k$, and for each $i\ne0$ some $k$ satisfies $\ell_i(v_k)=0$.
\end{enumerate}
\end{theorem}

When the derivative degree is constrained to be strictly smaller than~\(m\), the cancellation improves from polynomial to exponential. On the derivative-bounded coset families \(\cF_{m, d}(\Fq) := \{F = F_0^2 + T F_1^2 \in \M_{2m}(\Fq) : \deg F_1 \le d\}\) and their odd duals \(\cF_{m, d}^{\mathrm{odd}}(\Fq) := \{F = F_0^2 + T F_1^2 \in \M_{2m+1}(\Fq) : \deg F_0 \le d\}\), Witt--Hensel quadratic collapse reduces even-order correlations to quadratic character sums over~\(\Ftwo\), so Dickson's theorem yields exponential saving in~\(m\). Setting \(C_s := \max(2, \sqrt{6s} - 1)\), we obtain the following result.

\begin{theorem}[Exponential saving on derivative-bounded even-order $2s$-cosets]
\label{thm:2s-chowla}
Let \(q = 2^r\) \textup{(}\(r \ge 1\), including \(q = 2\)\textup{)}, \(s \ge 1\), and let \(\bfh = (h_1, \dots, h_{2s}) \in \Fq[T]^{2s}\) be pairwise distinct. Let \(\cA \subseteq \cF_{m, d}(\Fq)\) be any subset whose membership depends only on \((F_1, F_0 \bmod F_1)\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every fixed \(\theta \in (\frac{1}{2}, 1)\) and \(d = \lfloor \theta m \rfloor\), writing \(\delta(\theta) := \min(\theta - \frac{1}{2}, \frac{1-\theta}{2}) > 0\),
\[
\frac{1}{|\cF_{m, d}(\Fq)|} \left|\sum_{F \in \cA} \prod_{j=1}^{2s} \mu(F + h_j^2)\right| \;\ll_{q,\bfh,s,\theta}\; m^{C_s}\, q^{-\delta(\theta) m}.
\]
\item For \(H_{\max}(\bfh) := \max_j \deg h_j\) and every codimension \(1 \le \kappa \le \frac{m - H_{\max}(\bfh)}{2}\) \textup{(}\(d_1 = m - \kappa\); the density of this slice in \(\M_{2m}(\Fq)\) is \((q-1)q^{-\kappa}\)\textup{)}, the correlation summed over $\cA\cap\cS_{m,m-\kappa}(\Fq)$ and normalized by $|\cS_{m,m-\kappa}(\Fq)|$ is \(O_{q,\bfh,s}(m^2 q^{-(m/2-\kappa)} + m^{\sqrt{6s}-1} q^{-\kappa/2})\); on \(1 \le \kappa \le m/3\) both terms simplify jointly to \(O_{q,\bfh,s}(m^{C_s} q^{-\kappa/2})\).
\item \emph{Odd-shift dual:} For pairwise distinct \(\tilde{\bfh} \in \Fq[T]^{2s}\) and shifts \(h_j^{\mathrm{odd}} := T \tilde{h}_j^2\), the bounds of~\textup{(i)} and~\textup{(ii)} hold verbatim on \(\cF_{m, d}^{\mathrm{odd}}(\Fq)\) for any subset \(\cA^{\mathrm{odd}} \subseteq \cF_{m, d}^{\mathrm{odd}}(\Fq)\) determined by the odd coset data \((F_0, F_1 \bmod F_0)\).
\end{enumerate}
\end{theorem}

\begin{corollary}[All even Rademacher moments and antipodal sign-pattern equidistribution]
\label{cor:rademacher}
Let \(q = 2^r\), let \(\bfh \in \Fq[T]^L\) \textup{(}\(L \ge 1\)\textup{)} be pairwise distinct, fix \(\theta \in (\frac{1}{2}, 1)\) and \(d = \lfloor \theta m \rfloor\), and put \(\cF_{m, d}^{\mathrm{adm}}(\Fq) := \{F \in \cF_{m, d}(\Fq) : \mu^2(F + h_j^2) = 1\ \forall j\}\). Then \(|\cF_{m,d}^{\mathrm{adm}}(\Fq)| / |\cF_{m,d}(\Fq)| = c_q(\bfh) + O_{q,L}((d+1)^L q^{-d})\) with \(c_q(\bfh) := \prod_P (1 - \nu_{\bfh}(P) q^{-2\deg P}) > 0\) \textup{(}here \(\nu_{\bfh}(P)\) is the number of distinct residue classes of \(h_1, \dots, h_L\) modulo \(P\); the Euler product is strictly positive even when \(L \ge q\)\textup{)}. Setting \(S_L(F) := \sum_{j=1}^L \mu(F + h_j^2)\) and letting \(\varepsilon_1, \dots, \varepsilon_L \in \{\pm 1\}\) be i.i.d.\ fair Rademacher variables, for every \(r_0 \ge 1\) and every \(\bfeps \in \{\pm 1\}^L\) \textup{(}with \(L \ge 2\)\textup{)},
\[
\E_{F \in \cF_{m, d}^{\mathrm{adm}}}\bigl[S_L(F)^{2r_0}\bigr]
\;=\; \E\!\left[\left(\sum_{j=1}^L \varepsilon_j\right)^{2r_0}\right] + O_{q,\bfh,r_0,\theta}\!\bigl(m^{C_{\min(r_0,\lfloor L/2 \rfloor)}} q^{-\delta(\theta) m}\bigr),
\]
and every antipodal pair \(\{\bfeps, -\bfeps\}\) has limit density exactly \(2^{-(L-1)}\) with error
\[
O_{q,\bfh,\theta}(m^{C_{\lfloor L/2 \rfloor}} q^{-\delta(\theta) m}).
\]
\end{corollary}

\subsection{Previous Work}
\label{sec:prior-art}

Unconditional results on the function-field Chowla conjecture fall broadly into two asymptotic regimes. In the large-\(q\) limit (\(n\) fixed, \(q \to \infty\)), Carmon and Rudnick~\cite{CarmonRudnick2014} resolved the odd-characteristic case, and Carmon~\cite{Carmon2015} extended this to characteristic~\(2\) using Berlekamp's discriminant~\cite{Berlekamp1976} and Weil bounds; in the same limit, Bank, Bary-Soroker, and Rosenzweig~\cite{BankBarySorokerRosenzweig2015} established prime equidistribution in short intervals and arithmetic progressions. Large-\(q\) arguments, however, do not yield decay as \(n \to \infty\) for a fixed finite field, and in particular do not address \(q = 2\).

In the fixed-\(q\) limit (\(q\) fixed, \(n \to \infty\)), most unconditional results in odd characteristic rely on \(\ell\)-adic cohomology and hold under large-field hypotheses. Sawin and Shusterman~\cite{SawinShusterman2022} proved \(k\)-point Chowla over \(\Fq[T]\) for odd prime powers satisfying \(q > p^2 k^2 e^2\) (and the twin prime conjecture for \(q > 685{,}090\, p^2\)) via perverse sheaves, while Sawin~\cite{SawinShusterman2024Acta} obtained cancellation approaching square-root cancellation in squarefree progressions for sufficiently large fixed~\(q\). In related directions, Meilin~\cite{ArXiv240202480} established M\"obius--polynomial orthogonality under the hypothesis \(p > 2m\) (where \(m\) is the polynomial degree), and Bienvenu and L\^e~\cite{BienvenuLe2019} obtained exponential saving against linear phases at fixed~\(q\) as well as quadratic-phase cancellation for \(p > 2\). Without any restriction on the characteristic, Klurman, Mangerel, and Ter\"av\"ainen~\cite{KlurmanMangerelTeravainen2023LogChowla} proved two-point \emph{logarithmically weighted} Chowla over arbitrary \(\Fq[T]\).

More recently, preprints have studied truncated M\"obius sums~\cite{Chatterjee2026TruncatedMobius} and short sums~\cite{FouvryShparlinskiXi2026} over function fields. In characteristic~\(2\), Chen~\cite{Chen2026ShortIntervalsChar2} resolved the remaining short-interval case \(\{f + h : \deg h \le 2\}\) (with \(\deg f' \le 1\)) of Bank--Bary-Soroker--Rosenzweig via an explicit parity formula, and in a follow-up~\cite{Chen2026Char2MobiusChowla} evaluated M\"obius and Chowla sums on the same intervals, exhibiting fixed-degree intervals on which two-point correlations with constant shifts fail to cancel. Those results concern fixed-degree short intervals with errors measured in~\(q\) (of large-\(q\) type), whereas the present paper treats full-space averages at fixed~\(q\) as \(n \to \infty\); the two regimes are complementary and do not conflict.

By contrast, our results hold for every fixed characteristic-\(2\) finite field \(\Fq\) (including \(q = 2\)) and every fixed tuple of pairwise distinct shifts, using purely elementary characteristic-\(2\) tools: the trace phase, norm-kernel differencing, and \(T\)-duality. Because the cancellation is established in \(L^1\) across derivative fibres rather than only in global average, it immediately accommodates weights and restrictions in the derivative coordinate and combines with a Gram argument to yield nontrivial cancellation along prime fibres. In the single-point linear-phase case (\(L = 1\)), however, the exponential saving of Bienvenu and L\^e remains stronger than our polynomial bound.

\subsection{Outline of the Proof}
\label{sec:overview}

The argument proceeds in five main stages.

\smallskip
\noindent\textbf{1. Frobenius-split local phase and characteristic-$2$ residue collapse (Section~\ref{sec:local-engine}).}
Over any characteristic-\(2\) finite field \(\Fq\), the Stickelberger--Dal\'en--Swan--Berlekamp theorem expresses \(\mu(F)\) for squarefree \(F = F_0^2 + T F_1^2\) in terms of the \(\Tr_{\Fq/\Ftwo}\)-class of a \(2\)-adic Witt discriminant, or equivalently via the intrinsic characteristic-\(2\) Lagrange--Newton trace formula. Applying a second Frobenius split \(F_0 = A^2 + T B^2\), \(F_1 = C^2 + T D^2\) factors \(\prod_j \mu(F + h_j)\) into an infinity-place phase \(\Phi^\infty\) together with local characters \(\chi_P(a, b) = (-1)^{\Tr((b + \sigma D)^3 / (D^2(a + \sigma^2 b)))}\) at simple prime divisors \(P\) of the derivative (extended by \(0\) at poles). By the Laurent-residue formula, \(\Phi^\infty\) becomes constant on balanced Frobenius sub-boxes \(U_{\mathrm{bot}} = V_\alpha \times V_\beta\) of small codimension \(c \le 2\kappa - 1\).

\smallskip
\noindent\textbf{2. Three-step Frobenius-norm cubic annihilation (Sections~\ref{sec:local-engine}--\ref{sec:vdc-packing}).}
Because \(3! = 6 \equiv 0\) in characteristic~\(2\), taking three differences \(\delta_1, \delta_2, \delta_3\) inside the local Frobenius-norm kernel \(\YFN(P) := \{(\delta_A, \delta_B) \in U_{\mathrm{bot}} : P \mid (\delta_A^2 + T\delta_B^2)\}\) keeps all eight shifted points on the same pole fibre \(a + \sigma^2 b \bmod P\) and annihilates the cubic numerator identically. Iterating this step over a greedy partition \(B_1, \dots, B_t\) of the large simple primes of \(\mathrm{lcm}_i(F_1 + v^{(i)})\) into \(t \le 4L\) bins (each of degree \(\le m_{\mathrm{box}} - j_0\)), followed by a final \(\YFN(Q_*)\) completion step using the target \(Q_*\) from our three-case selector and the local Walsh bounds of Lemma~\ref{lem:3step-cubic-annihilation}(ii), drives good rows down to \(O_{q,\bfh,A}(m^{-A})\) and good column pairs to \(O_{q,\bfh}(m^{-4})\). Since any Boolean phase \(\Phi\) of ANF degree \(\le 2\) also reduces to a constant sign under \(3t + 2 \ge 2\) differences on a Frobenius sub-box, the same argument yields Theorem~\ref{thm:main-exp2}(iii).

\smallskip
\noindent\textbf{3. \(T\)-duality and the \(2 \times 2\) quadrant \(L^2\) estimate (Section~\ref{sec:exp2-assembly}).}
The single-step exponent-\(1\) rate \(O(n^{-1})\) is limited by the need to discard fibres whose derivatives have a prime factor \(P \mid M_i\) of degree close to \(m_{\mathrm{box}}\). To reach \((\log n)^2 / n^2\), we collect bad prime bands, squarefull tails, and Rankin tails into exceptional row and column sets \(E_1 \subset S_1\) and \(E_0 \subset S_0\) of densities \(\varrho_1, \varrho_0 = O_{q,\bfh}(\log m / m)\). Partitioning \(S_1 \times S_0\) into four quadrants then bounds the fibrewise \(L^1\) mean by
\[
(\text{good rows}: O(m^{-3})) \;+\; \varrho_1\varrho_0 \;+\; \sqrt{\varrho_1 \cdot \mathrm{Gram}_{L^2}(S_0 \setminus E_0)}.
\]
To estimate \(\mathrm{Gram}_{L^2}\), we reverse the order of summation and interchange \(F_0\) and \(F_1\) through the characteristic-\(2\) \(T\)-duality identities \(\mu(G^2 + T H^2) = -\mu(T G^2 + (T H)^2)\) when \(T \nmid G\), and \(\mu(T^2 G'^2 + T H^2) = -\mu(H^2 + T G'^2)\) when \(T \mid G\) and \(T \nmid H\) (while the term vanishes whenever \(T\) divides both \(G\) and \(H\)). Splitting the row space by the constant term of \(F_1\) ensures that on each sub-box either the whole block vanishes or one of these two identities applies pointwise. Both linear pullbacks preserve \(\YFN(P)\), preserve \(3\)-step cubic annihilation, and induce linear bijections on \((\Fq[T]/P)^2\), giving \(\mathrm{Gram}_{L^2} = O_{q,\bfh}(m^{-4})\). Substituting \(\varrho_1 \varrho_0 = O((\log m)^2/m^2)\) and \(\sqrt{\varrho_1 \cdot \mathrm{Gram}_{L^2}} = O(\sqrt{\log m}/m^{5/2})\) yields~\eqref{eq:main-exp2}, and Cauchy--Schwarz against \(I_q(m) \gg q^m / m\) gives~\eqref{eq:main-prime-fibre}.

\smallskip
\noindent\textbf{4. Square-dilation invariance for \(\lambda\) (Section~\ref{sec:liouville}).}
Expanding \(\prod_{i=1}^L \lambda(F + h_i)\) via \(\lambda(F) = \sum_{d^2 \mid F} \mu(F/d^2)\) produces CRT-compatible tuples \(\mathbf{d} = (d_1, \dots, d_L)\) with \(\Dlcm = \operatorname{lcm}_i d_i\), degree budget \(\sum_i \deg d_i \le \deg \Dlcm + B(\bfh)\), and dilated arguments \((\Dlcm/d_i)^2 G + (r + h_i)/d_i^2\). At a good prime, this dilation acts on local coordinates by a unit shear and introduces only an extra quadratic phase along each fixed pole fibre, which is still removed identically by three differences in the norm kernel. Summing the resulting dilated progression bound over compatible tuples establishes~\eqref{eq:main-liouville-chowla}.

\smallskip
\noindent\textbf{5. Derivative-bounded \(2s\)-cosets and quantitative applications (Sections~\ref{sec:even-cosets} and~\ref{sec:applications}).}
For \(\deg F_1 = m - \kappa\) in the range \(1 \le \kappa \le \deg F_1 - H_{\max}(\bfh)\) of Theorem~\ref{thm:collapse}, the infinity phase is shared by all \(2s\) square shifts and cancels, leaving a pure quadratic phase to which Dickson's bound and the kernel-moment lemma apply; counting the remaining low-degree fibres then yields Theorem~\ref{thm:2s-chowla} and Corollary~\ref{cor:rademacher}. Finally, combining our multi-fibre van der Corput estimate with affine box transport, modulus factorization \(M = S^2 M_{\mathrm{sf}}\), and Gowers--Cauchy--Schwarz gives the four applications in Theorem~\ref{thm:main-applications}.

\subsection{Organization of the Paper}
\label{sec:organization}

After fixing notation and standing conventions in Section~\ref{sec:notation}, we build the local characteristic-\(2\) engine in Section~\ref{sec:local-engine} (Frobenius-split phases, sub-box \(\Phi^\infty\) collapse, three-step cubic annihilation, and \(T\)-dual pullback invariance) and establish the multi-fibre van der Corput inequality, greedy bin packing, and arbitrary-power good-fibre bounds in Section~\ref{sec:vdc-packing}. Section~\ref{sec:exp2-assembly} combines these ingredients in the \(2 \times 2\) quadrant \(L^2\) assembly to prove Theorem~\ref{thm:main-exp2}. We then prove Theorem~\ref{thm:2s-chowla} and Corollary~\ref{cor:rademacher} on derivative-bounded cosets in Section~\ref{sec:even-cosets}, treat the Liouville function (Theorem~\ref{thm:main-liouville}) in Section~\ref{sec:liouville}, and derive the four applications for \(\mu\) (Theorem~\ref{thm:main-applications}) in Section~\ref{sec:applications}. The concluding Section~\ref{sec:concluding} discusses open problems and records the correspondence with the Lean~4.36 formalization. The accompanying Lean~4.36 formalization is publicly available on GitHub at \url{https://github.com/CappuChira/fq-char2-full-chowla-collapse} and archived on Zenodo at \url{https://doi.org/10.5281/zenodo.24787714}.

\section{Notation and Conventions}
\label{sec:notation}

This section fixes the notation used throughout the paper.

\subsection{Standing Conventions}
\label{sec:conventions}

\begin{itemize}[leftmargin=1.5em]
\item \emph{Field and indeterminate.} Throughout the paper, \(\Fq\) denotes exclusively a finite field of characteristic~\(2\) with \(q = 2^r\) (\(r \ge 1\), including \(q = 2\)). The polynomial indeterminate is always~\(T\) (writing \(\Fq[T]\), \(\Ftwo[T]\)). We set \(\psi_q(z) := (-1)^{\Tr_{\Fq/\Ftwo}(z)}\).
\item \emph{Degrees, boxes, and expectations.} We use natural degree \(\deg F \in \Z_{\ge 0}\) with \(\deg 0 = 0\) in degree hypotheses, while \(V_b := \{u \in \Fq[T] : \deg u < b\}\) always contains~\(0\) (for \(b = 0\), \(V_0 = \{0\}\) and \(|V_b| = q^b\)). Uniform probability averages over finite nonempty sets \(S\) are denoted \(\E_{x \in S}[\cdot] := |S|^{-1} \sum_{x \in S}(\cdot)\), and \(\mathbf{1}_E\) or \(\mathbf{1}[\mathcal{P}] \in \{0, 1\}\) denotes an indicator.
\item \emph{Asymptotic notation.} We write \(f = O_A(g)\) or \(f \ll_A g\) to mean \(|f| \le C(A) g\) with a constant \(C(A) > 0\) depending \emph{only} on the subscripted parameters~\(A\). In proofs we routinely enlarge implied constants so as to assume the degree parameter is sufficiently large.
\item \emph{Global notation.} Throughout the paper, \(\kappa\) denotes slice codimension, \(\Ssqf\) the squarefull part of \(F_1\), \(H_0, H_1\) Frobenius-box widths, \(H_{\max}(\bfh)\) the maximal shift degree, and \(\dANF\) Boolean ANF degree. In progression and BDH bounds, \(M\) (\(R = \deg M\)) denotes a monic modulus factored as \(M = S^2 M_{\mathrm{sf}}\) with conductor \(J = S M_{\mathrm{sf}}\); in the Liouville expansion, \(\Dlcm = \operatorname{lcm}_i d_i\) (\(k_{\mathrm{lcm}} = \deg \Dlcm\)) denotes a compatible square-divisor least common multiple. In the van der Corput and quadrant arguments, \(k_{\mathrm{st}}\) is the number of differencing steps, \(Q_*\) the completion modulus, \(R_{\mathrm{bad}}\) (\(d_{\mathrm{bad}} := \deg R_{\mathrm{bad}}\)) the modulus absorbing bad primes and squarefull parts, \(B_1, \dots, B_t\) the greedy bins, \(L_v \le L\) the number of distinct fibre shifts, \(\varrho_1, \varrho_0\) the bad-row and bad-column densities, and \(\cI_m(\Fq)\) (\(I_q(m) = |\cI_m(\Fq)|\)) the set of monic irreducibles of degree~\(m\). Symbols used only within a single section (such as local coordinates \(A, B\) or moment orders \(r_0\)) are introduced where they appear; \(\Delta(\bfh)\) denotes the shift-difference product and \(\Delta_\delta\) the difference operator.
\end{itemize}

\subsection{Notation Table}
\label{sec:notation-table}

Table~\ref{tab:notation} lists the main symbols used repeatedly in Sections~\ref{sec:local-engine}--\ref{sec:concluding}.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{5pt}
\caption{Notation.}
\label{tab:notation}
\begin{tabular}{@{}lp{8.6cm}l@{}}
\toprule
Symbol & Meaning / Convention & Ref. \\
\midrule
\(\Fq\), \(q = 2^r\) & Characteristic-\(2\) finite field (\(r \ge 1\)); \(\psi_q(z) = (-1)^{\Tr_{\Fq/\Ftwo}(z)}\) & \S\ref{sec:setting} \\
\(T\) & Polynomial indeterminate in \(\Fq[T]\) & \S\ref{sec:conventions} \\
\(\M_n(\Fq)\), \(V_b\), \(\cI_m(\Fq)\) & Monic degree-\(n\) polynomials (\(q^n\)); polynomials of degree \(< b\) (\(q^b\)); monic irreducibles of degree \(m\) (\(I_q(m) = |\cI_m(\Fq)|\)) & \S\ref{sec:setting}, Thm.~\ref{thm:main-exp2} \\
\(\mu(F)\), \(\lambda(F)\) & M\"obius \(\mu(F) = \mathbf{1}[\text{sqfree}](-1)^{\omega(F)}\) and Liouville \(\lambda(F) = (-1)^{\Omega(F)}\) (\(\mu(0)=\lambda(0)=0\)) & \S\ref{sec:setting} \\
\(F = F_0^2 + T F_1^2\) & Unique characteristic-\(2\) Frobenius splitting (\(F' = F_1^2\)); squarefree \(\iff \gcd(F_0, F_1) = 1\) & \eqref{eq:frob-split} \\
\(F_0 = A^2 + T B^2\), \(F_1 = C^2 + T D^2\) & Second Frobenius splitting; \(F_1 = c_0 M_1 \Ssqf\) with \(M_1\) squarefree, \(\Ssqf\) squarefull & \S\ref{sec:local-engine} \\
\(\aAS(F)\), \(\Phi^\infty_{F_1, R}(Q)\) & Artin--Schreier class in \(\Fq/\wp(\Fq)\) and infinity-place Boolean phase & \S\ref{sec:local-engine} \\
\(\chi_P^{(L)}\), \(\chi_B\) & Zero-extended local character modulo simple prime \(P\) (or squarefree \(B\)) on \(E_P^2\) (\(E_P = \Fq[T]/(P)\), \(q_P = q^{\deg P}\)) & \S\ref{sec:local-engine} \\
\(U_{\mathrm{bot}} = V_\alpha \times V_\beta\) & Balanced Frobenius sub-box (\(\alpha - \beta \in \{0, 1\}\), \(m_{\mathrm{box}} = \alpha + \beta\)) & \S\ref{sec:local-engine} \\
\(\YFN(B)\) & Frobenius-norm subgroup \(\{(\delta_A, \delta_B) \in U_{\mathrm{bot}} : B \mid (\delta_A^2 + T\delta_B^2)\}\) & \S\ref{sec:local-engine} \\
\(k_{\mathrm{st}}\), \(B_1, \dots, B_t\), \(Q_*\), \(j_0, j_{\mathrm{top}}\) & VdC step count (\(k_{\mathrm{st}} = 3t+1\), \(t \ge 0\)), greedy bins, three-case completion modulus, and logarithmic cutoffs & \S\ref{sec:vdc-packing} \\
\(E_1, E_0\), \(\varrho_1, \varrho_0\), \(\Gram\) & Bad row/column sets, densities \(\varrho_i = |E_i|/|S_i|\), and normalized Gram \(L^2\) average & \S\ref{sec:exp2-assembly} \\
\(\cF_{m,d}(\Fq)\), \(\cS_{m,d_1}(\Fq)\), \(\kappa\) & Derivative-bounded \(2s\)-family, fixed-degree derivative slice, and slice codimension \(\kappa = m - d_1\) & \S\ref{sec:main-theorems}, \S\ref{sec:even-cosets} \\
\(H_{\max}(\bfh)\), \(\Delta(\bfh)\) & Max shift degree \(\max_j \deg h_j\) and pairwise difference product \(\prod_{i<j}(h_i + h_j)\) & \S\ref{sec:main-theorems}, \S\ref{sec:witt-collapse} \\
\(\Dlcm\), \(k_{\mathrm{lcm}} = \deg \Dlcm\) & Compatible square-divisor lcm \(\operatorname{lcm}_i d_i\) and its degree & \S\ref{sec:liouville} \\
\(H_0, H_1\), \(\dANF\), \(\|g\|_{U^s}\) & Frobenius-box widths, Boolean ANF degree, and order-\(s\) Gowers norm on \(V_n\) & \S\ref{sec:main-theorems}, \S\ref{sec:applications} \\
\(M = S^2 M_{\mathrm{sf}}\), \(R = \deg M\), \(J\) & Monic AP/BDH modulus, its degree, and conductor \(J = S M_{\mathrm{sf}}\) & \S\ref{sec:main-theorems}, \S\ref{sec:applications} \\
\bottomrule
\end{tabular}
\end{table}

\section{Frobenius Splitting, Local Trace Phase, and Three-Step Annihilation}
\label{sec:local-engine}

This section collects the algebraic tools used throughout the paper: Frobenius splitting, the Stickelberger--Dal\'en--Swan--Berlekamp trace phase (in its $2$-adic Witt and characteristic-$2$ residue formulations), the Laurent-residue formula at the infinite place, three-step Frobenius-norm cubic annihilation, and local invariance under $T$-duality.

\subsection{Frobenius Splitting and the Local Trace Phase}
\label{sec:frob-and-phase}

Writing each \(F \in \Fq[T]\) uniquely as \(F(T) = F_0(T)^2 + T\, F_1(T)^2\), we have \(F'(T) = F_1(T)^2\) because \((P^2)' = 0\) in characteristic~\(2\), and hence \(\gcd(F, F') = \gcd(F_0, F_1)^2\). Since \(\Fq\) is perfect, \(F\) is squarefree if and only if \(\gcd(F_0, F_1) = 1\). Any nonzero derivative component factors uniquely as
\[
F_1 \;=\; c_0 M_1 \Ssqf, \qquad c_0 \in \Fq^\times,\qquad M_1 := \prod_{P \parallel F_1} P,\qquad \Ssqf := \prod_{\substack{P^e \parallel F_1 \\ e \ge 2}} P^e,
\]
where \(M_1\) is monic squarefree, \(\Ssqf\) is monic squarefull, and \(\gcd(M_1, \Ssqf) = 1\).

Let $W := W(\Fq)$ be the ring of $2$-typical Witt vectors over $\Fq$ and $W_3 := W/8W$. For any monic squarefree $F \in \M_n(\Fq)$ and any monic lift $\widetilde{F} \in W[T]$ of degree~$n$, the $2$-adic Stickelberger--Dal\'en--Swan--Berlekamp formula~\cite{Stickelberger1897,Dalen1955,Swan1962,Berlekamp1976} reads
\begin{equation}
\label{eq:witt-disc}
\Disc_T(\widetilde{F}) \;\equiv\; u^2\bigl(1 + 4\aAS(F)\bigr) \pmod{8}, \qquad \mu(F) \;=\; (-1)^{\deg F + \Tr_{\Fq/\Ftwo}(\aAS(F))},
\end{equation}
for some $u \in W^\times$ and a well-defined Artin--Schreier class $\aAS(F) \in \Fq / \wp(\Fq)$ ($\wp(z) := z^2 + z$). Equivalently, the absolute trace $\Tr_{\Fq/\Ftwo}(\aAS(F))$ can be computed purely inside characteristic~$2$ via the Lagrange--Newton residue sum without invoking $2$-typical Witt lifts.

Performing a second Frobenius split
\begin{equation}
\label{eq:double-frob}
F_0 \;=\; A^2 + T B^2, \qquad F_1 \;=\; C^2 + T D^2, \qquad F \;=\; A^4 + T^2 B^4 + T C^4 + T^3 D^4
\end{equation}
decouples the derivatives: $F_0' = B^2$ (independent of~$A$) and $F_1' = D^2$ (independent of~$C$). For any shift $h_j = u_j^2 + T v_j^2 \in \Fq[T]$, let $M_j := F_1 + v_j$, $A_j := A + u_{j,0}$, $B_j := B + u_{j,1}$, and write $E_P := \Fq[T]/(P)$ ($q_P := q^{\deg P}$), $\psi_P(z) := (-1)^{\Tr_{E_P/\Ftwo}(z)}$, and $\sigma_P := T^{1/4} \in E_P$ for any simple prime $P \parallel M_j$.

\begin{theorem}[Double-Frobenius localization and pure-cube simple-prime phase]
\label{thm:double-frob}
Let \(q = 2^r\) \textup{(}\(r \ge 1\)\textup{)} and let \(F_1 = c_0 \prod_{P^e \parallel F_1} P^e\) have degree \(d_1 \ge 1\), taking \(F_0 \in \M_m(\Fq)\) with \(d_1 < m\) in the even branch, and \(F_1 \in \M_m(\Fq)\) with \(\deg F_0 \le m\) in the odd branch. For a nonzero shift \(h_0 = h_{00}^2 + T h_{01}^2\) satisfying \(\gcd(F_0(F_0 + h_0), F_1) = 1\) together with \(\deg h_0 \le 2d_1 - m\) \textup{(}equivalently \(1 \le m - d_1 \le d_1 - \deg h_0\)\textup{)} in the even branch or \(\deg h_0 < m\) in the odd branch, the second-split coordinates \(A, B\) of \(F_0\) satisfy
\begin{equation}
\label{eq:crt-loc}
\mu(F_0^2 + T F_1^2)\,\mu\bigl((F_0 + h_0)^2 + T F_1^2\bigr)
\;=\; \prod_{P^e \parallel F_1} \chi_{P^e, F_1, h_0}\bigl(A \bmod P^e,\; B \bmod P^e\bigr),
\end{equation}
where each local factor is zero-extended whenever $P \mid F_0(F_0 + h_0)$ and otherwise equals $\chi_{P^e, F_1, h_0}(A, B) := (-1)^{\vartheta_{P^e, F_1}(A, B) + \vartheta_{P^e, F_1}(A + h_{00}, B + h_{01})}$, with
\[
\vartheta_{P^e, F_1}(A, B) \;=\; \Tr_{\Fq/\Ftwo}\!\left[\Res_P\!\left(\left(\frac{T B^2(B^4 + T D^4)}{(A^2 + T B^2) F_1^2} + \frac{T^3 D^6}{(A^2 + T B^2)^2 F_1}\right) dT\right)\right].
\]
In particular, at every simple prime $P \parallel F_1$ \textup{(}$e = 1$\textup{)},
\begin{equation}
\label{eq:pure-cube}
\vartheta_{P, F_1}(A, B) \;=\; \Tr_{E_P/\Ftwo}\!\left(\frac{(B + \sigma_P D)^3}{D^2 (A + \sigma_P^2 B)}\right).
\end{equation}
Assuming only the even or odd degree hypotheses stated above and \(\gcd(F_0, F_1) = 1\), the single-point formula reads
\begin{equation}
\label{eq:single-loc}
\mu(F_0^2 + T F_1^2) \;=\; (-1)^{\deg F + \Phi^\infty_{F_1}(F_0)} \prod_{P^e \parallel F_1} (-1)^{\vartheta_{P^e, F_1}(A, B)},
\end{equation}
for an infinity phase \(\Phi^\infty_{F_1}(F_0) \in \Ftwo\); on the odd branch, \(\Phi^\infty_{F_1}(F_0) = \Tr_{\Fq/\Ftwo}(m + c_{2m+1})\), where \(c_n = \binom{n}{2} + \binom{n}{3} + \binom{n}{4} \bmod 2\).
\end{theorem}

\begin{proof}
Set $U = F_0$, $M = F_1$, $p = U'$, and $r_1 = M'$, and define the closed-point
residue $\Res_P(\omega) := \sum_{P(\alpha)=0} \Res_{T=\alpha}(\omega) \in \Fq$
over the roots of $P$ in $\overline{\Fq}$. Since $F' = M^2$ and $\gcd(F, M) = 1$,
evaluating the characteristic-$2$ Berlekamp--Dal\'en symmetric root sum via Lagrange
interpolation across the roots of $F$ (with $c_n = \binom{n}{2} + \binom{n}{3} + \binom{n}{4} \bmod 2$) gives
\[
  \Tr_{\Fq/\Ftwo}(\aAS(F))
  = \Tr_{\Fq/\Ftwo}\!\left(
      c_n + \sum_{Q \mid F} \Res_Q\!\left(\frac{N}{F M^2}\,dT\right)
    \right),
\]
where $N = T(p^2 + T r_1^2)(U p + T M r_1) + T U p M r_1$.
Applying the residue theorem on $\mathbb{P}^1$ to $\omega = \frac{N}{F M^2}\,dT$
(whose poles lie at the roots of $F$, the prime divisors of $M$, and $\infty$,
with $\Res_\infty(\omega) = -[T^{-1}]\frac{N}{F M^2} = [T^{-1}]\frac{N}{F M^2}$
in characteristic~$2$) splits the root sum over $Q \mid F$ into $[T^{-1}]\frac{N}{F M^2}$
plus $\sum_{P^e \parallel M} \Res_P(\omega)$.

Since $F = U^2 + T M^2$, we have $\frac{N}{F M^2} - \frac{N}{U^2 M^2} = \frac{T N}{F U^2}$,
which is regular at every prime divisor of $M$. Moreover, using $p = B^2$ and $r_1 = D^2$,
$\frac{N}{U^2 M^2}\,dT$ differs from the displayed local differential by
\[
  \left(\left(\frac{T p}{U}\right)^2 + \frac{T p}{U}\right)\frac{M'}{M}\,dT,
\]
whose closed-point residue at $P^e \parallel M$ is $e$ times the $\Fq$-trace of an
Artin--Schreier difference in $E_P$ and hence has vanishing $\Ftwo$-trace.
At a simple prime $P \parallel M$, changing variables to the local parameter $s = M(T)$
gives $dT = ds / M'(T)$ with $M'(T) = D(T)^2$ and $M''(T) \equiv 0$; thus the double-pole
residue at each root of $P$ equals $(\partial_T V)/D^4$ for $V = T B^2(B^4 + T D^4)/U$.
Writing $t = \sigma_P^4, b, d \in E_P$ for the reductions of $T, B, D$ and
$x = A + \sigma_P^2 B \bmod P$ (so $U \equiv x^2 \bmod P$), summing the double-pole and
simple-pole residues yields
\[
  \left(\frac{b^3}{d^2 x}\right)^2
  + \left(\frac{\sigma_P^2 b}{x}\right)^4
  + \left(\frac{\sigma_P^2 b^4 + \sigma_P^6 d^4}{d^2 x^2}\right)^2
  \in E_P.
\]
Applying $\Tr_{E_P/\Ftwo}(z^2) = \Tr_{E_P/\Ftwo}(z)$ gives
$\frac{b^3}{d^2 x} + \frac{\sigma_P^2 b}{x} + \frac{\sigma_P^2 b^4 + \sigma_P^6 d^4}{d^2 x^2}$,
which differs from $(b + \sigma_P d)^3/(d^2 x)$ by the Artin--Schreier differences of
$\sigma_P b^2/(d x)$ and $\sigma_P^3 d/x$, proving~\eqref{eq:pure-cube}.

The infinity contribution in~\eqref{eq:single-loc} is the absolute trace of $c_n + [T^{-1}]\frac{N}{F M^2}$. On the odd branch, inspecting leading terms shows that the coefficient $[T^{-1}]\frac{N}{F M^2}$ equals $m \bmod 2$, independent of~$F_0$; on the even branch, invariance under shifts of degree at most $2d_1 - m$ follows from the Laurent computation in Subsection~\ref{sec:subbox-phi}. Multiplying two instances of~\eqref{eq:single-loc} then yields~\eqref{eq:crt-loc}.
\end{proof}

\subsection{\texorpdfstring{Laurent-Residue Formula and Sub-Box Constancy of $\Phi^\infty$}{Laurent-Residue Formula and Sub-Box Constancy of Phi-infinity}}
\label{sec:subbox-phi}

Write $F_0=R+SQ$, where $S$ is the monic part of $F_1$, $\deg R<d_1$, and $Q\in\M_\kappa(\Fq)$. Let $B_0=\lfloor F_0 F_0'/F_1^2\rfloor$, with $\lfloor\cdot\rfloor$ denoting the polynomial part at infinity. For $d_1<m$, in the numerator of $N/(F F_1^2)$ the terms $T^2F_1F_1'(F_0')^2$ and $T^2F_0F_0'(F_1')^2$ cancel at degree $2m+2d_1-1$, the term $T^3F_1(F_1')^3$ has lower degree, and $TF_0F_0'F_1F_1'$ contributes $(m\bmod 2)(d_1\bmod 2)$. Replacing $F$ by $F_0^2$ in the remaining term shifts the coefficient by $m\bmod 2$, and taking the polynomial part of $F_0F_0'/F_1^2$ then gives
\begin{equation}
\label{eq:master-laurent}
\Phi^\infty_{F_1}(F_0)=c_{m,d_1,r}
 +\Tr_{\Fq/\Ftwo}\!\left([T^{-1}]\!\left(T B_0 \left(\frac{F_0'}{F_0}\right)^2\right)\right),
\end{equation}
where $c_{m,d_1,r}=\Tr_{\Fq/\Ftwo}(c_{2m}+m+md_1)$ with integers read in the field. Indeed, the Laurent remainder after taking the polynomial part has order at most $T^{-1}$, and $T(F_0'/F_0)^2$ has order at most $T^{-1}$.

\begin{theorem}[Sub-box constancy of $\Phi^\infty$]
\label{thm:doublefrob-phi}
Let $F_0 = A^2 + T B^2 \in \M_m(\Fq)$, $F_1 \ne 0$ of degree $d_1$, and $\kappa := m - d_1 \ge 1$. Then
\[
\Phi^\infty(F_0, F_1) \;=\; c_{m, d_1, r} \;+\; \Tr_{\Fq/\Ftwo}\!\left([T^{-1}]\!\left(\left\lfloor \frac{AB}{F_1}\right\rfloor \frac{B^2}{A^2 + T B^2}\right)\right).
\]
Consequently, fixing $F_0$ modulo $V_b$, where $b=\max(0,m-2\kappa+1)$, gives balanced sub-boxes $x_0+(V_{\lceil b/2\rceil}\times V_{\lfloor b/2\rfloor})$ of codimension $c=m-b\le 2\kappa-1$ on which $\Phi^\infty$ is constant.
\end{theorem}

\begin{proof}
Divide \(AB = Q_{AB} F_1 + R_{AB}\) and \(B^2 = Q_{BB} F_1 + R_{BB}\), where each remainder is either zero or of degree less than~\(d_1\). When \(d_1 = 0\) both remainders vanish, and otherwise \(R_{AB}^2 + T R_{BB}^2\) is zero or of degree less than \(2d_1\); in either case \(B_0 = Q_{AB}^2 + T Q_{BB}^2\). Since the square \((T Q_{BB} F_0'/F_0)^2\) has no \(T^{-1}\) coefficient and \([T^{-1}](T G^2) = ([T^{-1}] G)^2\), taking the absolute trace in~\eqref{eq:master-laurent} yields the stated formula.

Now suppose \(F_0\) varies by an element of \(V_b\) with \(b = \max(0, m - 2\kappa + 1)\) (the case \(b = 0\) gives singleton sub-boxes). Its split coordinates then vary inside \(V_{\lceil b/2 \rceil} \times V_{\lfloor b/2 \rfloor}\), so the change in \(AB\) has degree less than~\(d_1\), leaving \(Q_{AB}\) unchanged, while the change in \(B^2/F_0\) has order at most \(T^{-2\kappa - 1}\) at infinity. Since \(\deg Q_{AB} \le \kappa - 1\), the coefficient \([T^{-1}]\) above remains constant on each sub-box.
\end{proof}

\subsection{Three-Step Frobenius-Norm Cubic Phase Annihilation}
\label{sec:3step-cubic}

Fix a balanced sub-box $U_{\mathrm{bot}} = V_\alpha \times V_\beta$ ($\alpha - \beta \in \{0, 1\}$, $m_{\mathrm{box}} := \alpha + \beta$). For any monic squarefree $B \in \Fq[T]$ with $\deg B \le m_{\mathrm{box}} - 1$, define the \emph{Frobenius-norm kernel subgroup}
\[
\YFN(B) \;:=\; \bigl\{(\delta_A, \delta_B) \in U_{\mathrm{bot}} : B \mid (\delta_A^2 + T \delta_B^2)\bigr\}.
\]
Because $(a, b) \mapsto a^2 + T b^2$ is an isomorphism of additive groups from $U_{\mathrm{bot}}$ onto $V_{m_{\mathrm{box}}}$ (semilinear with respect to Frobenius: $(ca, cb) \mapsto c^2(a^2 + T b^2)$), $\YFN(B)$ is an $\Fq$-subspace of cardinality $|\YFN(B)| = q^{m_{\mathrm{box}} - \deg B}$.

Given $L$ shifts $h_j = u_j^2 + T v_j^2$ grouped by their $L_v \le L$ distinct fibre shifts $v^{(1)}, \dots, v^{(L_v)}$ (setting $M_i := F_1 + v^{(i)}$ and $U_i := \{u_j : v_j = v^{(i)}\}$, $|U_i| = \ell_i$), let $B_{\mathrm{bad}}(\bfh) := T \prod_i \prod_{u \neq u' \in U_i} (u + u') \prod_{i < i'} (v^{(i)} + v^{(i')})$. A simple prime $P \parallel M_i$ with $P \nmid B_{\mathrm{bad}}(\bfh)$ is called a \emph{good simple prime}; for such~$P$, the reductions $S_i := \{\sqrt{u\bmod P}:u\in U_i\} \subset E_P$ are pairwise distinct of size $\ell_i$, and the local product character is
\[
\chi_{P, M_i}^{(U_i)}(a, b) \;:=\; \mathbf{1}\bigl[(a + \sigma_P^2 b) \notin S_i\bigr] \prod_{u = u_0^2 + T u_1^2 \in U_i} \psi_P\!\left(\frac{(b + u_1 + \sigma_P D_i)^3}{D_i^2 (a + u_0 + \sigma_P^2(b + u_1))}\right),
\]
where \(M_i = C_i^2 + T D_i^2\) and each local factor is understood to vanish at its poles (with the displayed fractions evaluated only off the pole set). For any squarefree \(B \mid \mathrm{lcm}_i M_i\) of degree \(\deg B \le m_{\mathrm{box}} - 1\) whose prime factors are all good simple primes, we write \(\chi_B(x) := \prod_{P \mid B} \chi_{P, M_{i(P)}}^{(U_{i(P)})}(x \bmod P)\) and denote the discrete difference operator by \((\Delta_\delta g)(x) := g(x)\, g(x + \delta)\). Throughout this section, local Walsh transforms on \(E_P^2\) are unnormalized character sums, whereas Walsh transforms on \(V_n\) are normalized averages.

\begin{lemma}[Three-step Frobenius-norm cubic annihilation and local Walsh bound]
\label{lem:3step-cubic-annihilation}
Let $q = 2^r$ \textup{(}$r \ge 1$\textup{)} and $U_{\mathrm{bot}} = V_\alpha \times V_\beta$ with $\alpha - \beta \in \{0, 1\}$, $m_{\mathrm{box}} = \alpha + \beta$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every good simple prime $P \parallel M_i$ \textup{(}$\deg P \le m_{\mathrm{box}} - 1$\textup{)} and any three shifts $\delta_1, \delta_2, \delta_3 \in \YFN(P)$,
\[
\Delta_{\delta_1}\Delta_{\delta_2}\Delta_{\delta_3}\,\chi_{P, M_i}^{(U_i)}(a, b)
\;=\; \mathbf{1}\bigl[(a + \sigma_P^2 b) \bmod P \notin S_i\bigr]
\]
identically on $E_P^2$. Consequently, for any $k_{\mathrm{st}} \ge 3$ shifts containing three elements of $\YFN(B)$,
\[
\frac{1}{|U_{\mathrm{bot}}|} \sum_{x \in x_0 + U_{\mathrm{bot}}} \bigl|1 - \Delta_{\boldsymbol{\delta}}\,\chi_B(x)\bigr|
\;\le\; 2^{k_{\mathrm{st}} - 3} L \sum_{P \mid B} q^{-\deg P}.
\]
\item For any $k_{\mathrm{st}} \ge 1$ outer shifts $\delta_0, \dots, \delta_{k_{\mathrm{st}}-1} \in E_P^2$ and final shift $\delta_{k_{\mathrm{st}}} \in E_P^2$ with $\delta_{k_{\mathrm{st}}, 1} + \sigma_P^2 \delta_{k_{\mathrm{st}}, 2} = 0$ and $\delta_{k_{\mathrm{st}}, 2} \neq 0$, whenever the iterated symmetric difference $S_i^{(k_{\mathrm{st}})}$ \textup{(}$S_i^{(0)} := S_i,\quad S_i^{(j+1)} := S_i^{(j)} \triangle (S_i^{(j)} + (\delta_{j,1} + \sigma_P^2\delta_{j,2}))$\textup{)} is nonempty,
\[
\max_{\zeta \in E_P^2} \bigl|\widehat{\Delta_{\delta_0}\cdots\Delta_{\delta_{k_{\mathrm{st}}}}\chi_{P, M_i}^{(U_i)}}(\zeta)\bigr|
\;\le\; 2\bigl|S_i^{(k_{\mathrm{st}})}\bigr|\, q_P
\;\le\; 2^{k_{\mathrm{st}} + 1} \ell_i\, q_P.
\]
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), every $\delta_j = (\delta_{j,A}, \delta_{j,B}) \in \YFN(P)$ satisfies $\delta_{j,A} + \sigma_P^2 \delta_{j,B} \equiv 0 \pmod{P}$. Setting $x := a + \sigma_P^2 b \in E_P$ and $y := b + \sigma_P D_i \in E_P$, all eight shifts $(a,b) + \sum_{j=1}^3 \varepsilon_j \delta_j$ share the same coordinate $x$ and hence the same pole set and denominators $D_i^2(x + \eta_u)$, while in characteristic~$2$ the trilinear term cancels identically:
\[
\sum_{\varepsilon \in \{0,1\}^3} \bigl(y + \varepsilon_1 s_1 + \varepsilon_2 s_2 + \varepsilon_3 s_3\bigr)^3 \;=\; 6\, s_1 s_2 s_3 \;=\; 0.
\]
Thus $\Delta_{\delta_1}\Delta_{\delta_2}\Delta_{\delta_3}\chi_{P, M_i}^{(U_i)}$ equals $1$ whenever $x \notin S_i$ and $0$ otherwise. Including $k_{\mathrm{st}} - 3$ outer shifts produces at most $2^{k_{\mathrm{st}}-3}\ell_i$ excluded residue classes of $a^2 + T b^2 \bmod P$, each of proportion $q^{-\deg P}$ on $U_{\mathrm{bot}}$, and summing over $P \mid B$ gives~(i).

For~(ii), set \(R(x) = \sum_{\eta \in S_i^{(k_{\mathrm{st}})}} (x + \eta)^{-1}\) and write \(s_0 \neq 0\) for the last increment in~\(y\). Off the excluded poles, the \(y\)-dependent terms in the trace are \(s_0 D_i^{-2} R(x) y^2 + s_0^2 D_i^{-2} R(x) y\), so for a Walsh frequency with \(y\)-component~\(\xi\), character orthogonality forces \(\sqrt{s_0 D_i^{-2} R(x)} + s_0^2 D_i^{-2} R(x) = \xi\). Squaring gives a quadratic equation with nonzero leading coefficient for the nonconstant rational function \(R(x)\), and clearing denominators yields a nonzero polynomial equation of degree at most \(2|S_i^{(k_{\mathrm{st}})}|\). Since each admissible~\(x\) contributes at most~\(q_P\) to the sum, the claimed bound follows.
\end{proof}

\subsection{\texorpdfstring{$T$-Duality and Local Pullback Invariance}{T-Duality and Local Pullback Invariance}}
\label{sec:tdual-local}

In Section~\ref{sec:exp2-assembly}, bounding the Gram $L^2$ average requires swapping the roles of $F_0$ and $F_1$: we fix $G = F_0 + u_j$ and sum over $H = F_1$. Depending on whether $T \mid G$, there are two characteristic-$2$ $T$-duality identities:
\begin{align}
\label{eq:tdual-sharp}
\text{\textbf{Type $\sharp$ ($T \nmid G$):}} \qquad &\mu(G^2 + T H^2) \;=\; -\mu\bigl((T H)^2 + T G^2\bigr), \\
\label{eq:tdual-star}
\text{\textbf{Type $*$ ($T \mid G$, $G = T G'$, $T \nmid H$):}} \qquad &\mu(T^2 G'^2 + T H^2) \;=\; -\mu\bigl(H^2 + T G'^2\bigr).
\end{align}
Indeed, in Type~$\sharp$ we have $T(G^2 + T H^2) = (T H)^2 + T G^2$ with $\gcd(T, G^2 + T H^2) = 1$, while in Type~$*$ we have $T(H^2 + T G'^2) = T^2 G'^2 + T H^2$ with $\gcd(T, H^2 + T G'^2) = 1$ since $T \nmid H$. When $T$ divides both $G$ and $H$, the polynomial $G^2 + T H^2$ is divisible by~$T^2$ and hence $\mu(G^2 + T H^2) = 0$; in Subsection~\ref{sec:step2-gram} we separate these vanishing blocks by fixing the constant term of~$H$.

On an even-shift box $(A, B) \in U_{\mathrm{bot}}$ after scaling by $\gamma \in \Fq^\times$ (coming from leading-coefficient normalization), the two $T$-dual linear pullbacks are defined on $U_{\mathrm{bot}} = V_\alpha \times V_\beta$ by
\[
\tau_{\gamma, \sharp}(\delta_1, \delta_2) \;:=\; (\gamma T \delta_1,\, \gamma T \delta_2), \qquad
\tau_{\gamma, *}(\delta_1, \delta_2) \;:=\; (\gamma T \delta_2,\, \gamma \delta_1),
\]
with corresponding Frobenius-norm scalings $\lambda_\sharp(\gamma) := \gamma^2 T^2$ and $\lambda_*(\gamma) := \gamma^2 T$, so that
\[
\bigl(\tau_{\gamma, \sharp}(\delta)\bigr)_1^2 + T\bigl(\tau_{\gamma, \sharp}(\delta)\bigr)_2^2 \;=\; \lambda_\sharp(\gamma)(\delta_1^2 + T\delta_2^2), \qquad
\bigl(\tau_{\gamma, *}(\delta)\bigr)_1^2 + T\bigl(\tau_{\gamma, *}(\delta)\bigr)_2^2 \;=\; \lambda_*(\gamma)(\delta_1^2 + T\delta_2^2).
\]

\begin{proposition}[Direct and $T$-dual local pullback invariance]
\label{prop:tdual-local-invariance}
Let $P \in \Fq[T]$ be any monic irreducible with $P \neq T$ and $\deg P \le m_{\mathrm{box}} - 1$, and let $\gamma \in \Fq^\times$ and $\mathrm{tp} \in \{\sharp, *\}$. Then:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The linear map $\tau_{\gamma, \mathrm{tp}}$ preserves the norm-kernel congruence modulo $P$: $P\mid(\delta_1^2+T\delta_2^2)\iff P\mid\bigl(\tau_{\gamma,\mathrm{tp}}(\delta)_1^2+T\tau_{\gamma,\mathrm{tp}}(\delta)_2^2\bigr)$.
\item Pullback preserves $3$-step cubic annihilation: for any $\delta_1, \delta_2, \delta_3 \in \YFN(P)$,
\[
\Delta_{\delta_1}\Delta_{\delta_2}\Delta_{\delta_3}\bigl(\chi_{P, M_i}^{(U_i)} \circ \tau_{\gamma, \mathrm{tp}}\bigr)(a, b)
\;=\; \mathbf{1}\bigl[a_\tau + \sigma_P^2 b_\tau \notin S_i\bigr],
\]
where $(a_\tau, b_\tau) := \tau_{\gamma, \mathrm{tp}}(a, b) \bmod P$.
\item $\tau_{\gamma, \mathrm{tp}}$ induces an $\Fq$-linear bijection on $E_P^2$; if the image shifts $\tau_{\gamma,\mathrm{tp}}(\delta_0),\dots,\tau_{\gamma,\mathrm{tp}}(\delta_{k_{\mathrm{st}}})$ satisfy all hypotheses of Lemma~\ref{lem:3step-cubic-annihilation}(ii), the pulled-back $2$D Walsh $L^\infty$ bound is unchanged:
\[
\max_{\zeta \in E_P^2} \bigl|\widehat{\Delta_{\delta_0}\cdots\Delta_{\delta_{k_{\mathrm{st}}}}(\chi_{P, M_i}^{(U_i)} \circ \tau_{\gamma, \mathrm{tp}})}(\zeta)\bigr|
\;\le\; 2^{k_{\mathrm{st}} + 1} \ell_i\, q_P.
\]
\end{enumerate}
\end{proposition}

\begin{proof}
Because \(P \neq T\) and \(\gamma \in \Fq^\times\), both norm scalars \(\lambda_\sharp(\gamma)\) and \(\lambda_*(\gamma)\) are units modulo~\(P\), which yields~(i). Part~(ii) then follows by applying Lemma~\ref{lem:3step-cubic-annihilation}(i) to the reduced image shifts. Finally, since \(\tau_{\gamma, \mathrm{tp}}\) induces an automorphism of~\(E_P^2\), its dual transpose simply permutes the Walsh frequencies, so Lemma~\ref{lem:3step-cubic-annihilation}(ii) gives~(iii) under the stated hypotheses.
\end{proof}

\section{Multi-Fibre Relative-Gowers van der Corput, Greedy Packing, and Arbitrary-Power Decay}
\label{sec:vdc-packing}

We now convert the local three-step annihilation of Section~\ref{sec:local-engine} into a global sub-box bound supporting arbitrary polynomial power $O_{q,\bfh,A}(m^{-A})$ and uniform quadratic-ANF twists.

\subsection{Multi-Fibre Relative-Gowers VdC for Quadratic ANF Phases}
\label{sec:multifibre-vdc}

Fix a balanced sub-box \(x_0 + U_{\mathrm{bot}}\), set \(b = m_{\mathrm{box}} = \alpha + \beta\), and write \(N(a, b') = a^2 + T(b')^2\). In the direct setting the derivative moduli are \(M_i = F_1 + v^{(i)}\) as in Section~\ref{sec:3step-cubic}, while in the \(T\)-dual setting we use the moduli \(G\) or \(G/T\) from~\eqref{eq:tdual-sharp}--\eqref{eq:tdual-star}, normalized to be monic. We restrict to sub-boxes on which these types are fixed and the infinity signs are constant, noting that any sub-box on which a factor vanishes identically contributes zero.

An \emph{admissible split} consists of monic polynomials \(R_{\mathrm{bad}}, B_1, \dots, B_t, Q_*\) with \(2\deg R_{\mathrm{bad}} + 2 \le b\). We collect into \(R_{\mathrm{bad}}\) all bad shift primes, repeated prime powers, and local primes of degree at most~\(j_0\) (with multiplicity large enough that the period of each absorbed local factor divides~\(R_{\mathrm{bad}}\)), together with \(T\) and any primes shared across the two columns in the dual setting. Every remaining prime is a good simple prime belonging to a single group of factors with common derivative modulus, and appears once in one of the pairwise coprime squarefree polynomials \(B_1, \dots, B_t, Q_*\) (all coprime to \(R_{\mathrm{bad}}\)), subject to \(\deg B_j \le b - j_0\) and \(\alpha \le \deg Q_* < b\) with \(\deg Q_* \ge 1\). Up to a constant sign, the product on the sub-box therefore factors as
\[
 f(x)=(-1)^{\Phi(x)} f_{\mathrm{bad}}(x)\chi_{Q_*}(x)\prod_{j=1}^t\chi_{B_j}(x),
\]
where \(|f_{\mathrm{bad}}| \le 1\) depends only on the two coordinates modulo \(R_{\mathrm{bad}}\). In the \(T\)-dual setting each local character is composed with the corresponding affine pullback; away from~\(T\), this map is a bijection on residue pairs whose linear part multiplies~\(N\) by a unit modulo the prime.

\begin{proposition}[Direct and $T$-dual multi-fibre relative-Gowers VdC]
\label{prop:multifibre-vdc}
For an admissible split, let $L_{\mathrm{eff}}$ be the number of M\"obius factors and assume $\dANF(\Phi)\le2$. Put $a=m_{\mathrm{box}}-\deg Q_*$, $\omega=\omega(Q_*)$, and $k_{\mathrm{st}}=3t+1$. Then
\begin{equation}
\label{eq:multifibre-vdc}
\left|\E_{x\in x_0+U_{\mathrm{bot}}} f(x)\right|
\le \left(E_{\mathrm{ind}}+\sqrt{q^{-a}+\omega q^{-j_0}+E_{\mathrm{stab}}+
 ((2^{k_{\mathrm{st}}+1} L_{\mathrm{eff}})^\omega q^{-a})}\right)^{1/2^{k_{\mathrm{st}}}},
\end{equation}
\[
\begin{aligned}
 E_{\mathrm{ind}}&=2^{\max(0,k_{\mathrm{st}}-3)}L_{\mathrm{eff}}
       \sum_{j=1}^t\sum_{P\mid B_j}q^{-\deg P},\\
 E_{\mathrm{stab}}&=\omega\,2^{k_{\mathrm{st}}} L_{\mathrm{eff}}
      \left(q^{-j_0}+q^{-(m_{\mathrm{box}}-2\deg R_{\mathrm{bad}})}
        +\max_{1\le j\le t}q^{-(m_{\mathrm{box}}-\deg B_j)}\right).
\end{aligned}
\]
The maximum over no bins is $0$.
\end{proposition}

\begin{proof}
We first eliminate \(f_{\mathrm{bad}}\). Write \(R = R_{\mathrm{bad}}\) and \(g = (-1)^\Phi \chi_{Q_*} \prod_{j=1}^t \chi_{B_j}\). Since \(f_{\mathrm{bad}}\) is constant on each coset of the subgroup
\[
 H_R=R\bigl(V_{\alpha-\deg R}\times V_{\beta-\deg R}\bigr)
\]
inside the box (and \(|f_{\mathrm{bad}}| \le 1\)), applying Cauchy--Schwarz along cosets of \(H_R\) gives \(|\E f|^2 \le \E_{\delta_0 \in H_R} \E_x \Delta_{\delta_0} g(x)\), with zeros of \(f_{\mathrm{bad}}\) causing no difficulty. Note that under the Frobenius norm~\(N\), the subgroup \(H_R\) maps onto \(R^2 V_{b - 2\deg R}\), whereas \(\YFN(B)\) maps onto \(B V_{b - \deg B}\).

Next, for each bin \(B_j\) we perform three successive Cauchy--Schwarz steps along \(\YFN(B_j)\), using \(|\E_x G(x)|^2 \le \E_{\delta \in H} \E_x \Delta_\delta G(x)\) together with Jensen's inequality over the previously chosen directions; altogether this raises the average to the \(2^{k_{\mathrm{st}}}\)-th power. By Lemma~\ref{lem:3step-cubic-annihilation}(i), the three directions drawn from \(\YFN(B_j)\) annihilate the cubic phase of \(\chi_{B_j}\), while the remaining \(k_{\mathrm{st}} - 3\) directions translate its support indicator at most \(2^{k_{\mathrm{st}} - 3}\) times. Because \(N\) is uniform modulo each \(P \mid B_j\) (and an affine pullback simply rescales and translates the residue), each forbidden class has proportion \(q^{-\deg P}\), so removing all bin indicators via the union bound incurs an error at most \(E_{\mathrm{ind}}\).

We now carry out the completion step modulo \(Q_*\). Holding the \(k_{\mathrm{st}}\) outer directions fixed, we apply one final Cauchy--Schwarz step along \(\YFN(Q_*)\) and then Cauchy--Schwarz over the outer average, which produces the square root in~\eqref{eq:multifibre-vdc}. The terminal direction \(\delta_* \in \YFN(Q_*)\) vanishes with probability \(q^{-a}\). Writing \(N(\delta_*) = Q_* w\) with \(w\) uniform on \(V_a\), for any \(P \mid Q_*\) we have \(P \mid N(\delta_*)\), so both coordinates of \(\delta_*\) vanish modulo~\(P\) if and only if the second coordinate vanishes modulo~\(P\). Differentiating the norm shows that the latter is equivalent to \(P^2 \mid N(\delta_*)\) (as \(P\) is separable), so nonzero exceptional directions at~\(P\) correspond to \(0 \neq w\) with \(P \mid w\), an event of probability at most \(q^{-\deg P}\); any \(T\)-dual pullback preserves this criterion because it is invertible and preserves the norm-zero line.

To control the degeneration of iterated pole sets, consider for each \(P \mid Q_*\) the first outer step at which the iterated symmetric difference becomes empty. If the preceding nonempty set has size~\(s\), then the translation must lie in its stabilizer, which has cardinality at most~\(s\) (as seen by evaluating at any fixed element of the set). After \(j\) outer steps the set has size at most \(2^j L_{\mathrm{eff}}\), and on any direction subgroup with norm image \(D V_e\) (\(P \nmid D\)), reducing the norm modulo~\(P\) and taking the unique square root in \(E_P\) shows that each residue of the pole coordinate occurs with probability at most \(q^{-\min(e, \deg P)} \le q^{-e} + q^{-\deg P}\). Applying this with \((D, e) = (R^2, b - 2\deg R)\) or \((B_j, b - \deg B_j)\) and summing \(2^j L_{\mathrm{eff}}\) over \(0 \le j < k_{\mathrm{st}}\) (giving at most \(2^{k_{\mathrm{st}}} L_{\mathrm{eff}}\)) and over all \(P \mid Q_*\) yields the stabilizer error \(E_{\mathrm{stab}}\).

On all remaining direction tuples, Lemma~\ref{lem:3step-cubic-annihilation}(ii) supplies the unnormalized local Walsh bound \(2^{k_{\mathrm{st}} + 1} L_{\mathrm{eff}} q^{\deg P}\) (preserved under affine pullbacks by Proposition~\ref{prop:tdual-local-invariance}(iii)). Since \(\deg Q_* \ge \alpha\), the reduction of the sub-box into \((\Fq[T]/Q_*)^2\) is injective onto an affine additive subspace, whose indicator has normalized Fourier coefficients of total \(L^1\) mass~\(1\). Completing the sum on this image and multiplying the local bounds across \(P \mid Q_*\) produces an unnormalized bound of \((2^{k_{\mathrm{st}} + 1} L_{\mathrm{eff}})^\omega q^{\deg Q_*}\), which upon dividing by \(q^b\) gives the final term under the square root. Finally, because \(k_{\mathrm{st}} + 1 \ge 2\), the Boolean phase \((-1)^\Phi\) reduces to a constant sign for each tuple of directions. Assembling these estimates proves~\eqref{eq:multifibre-vdc}.
\end{proof}

\subsection{Uniform Tail Estimates, Three-Case Selection, and Greedy Bin Packing}
\label{sec:packing-tails}

To obtain arbitrary polynomial decay $O_{q,\bfh,A}(m^{-A})$ from Proposition~\ref{prop:multifibre-vdc}, we need explicit uniform tail estimates and a Selberg-free decomposition of the large primes of $\mathrm{lcm}_i M_i$. Fix a logarithmic threshold $j_0 \ge 1$. For any polynomial $M \in \Fq[T]$, let $\mathcal{P}_{\le j_0}(M)$ denote the $j_0$-smooth part of $M$, $\Ssqf(M)$ its squarefull part, and $M^{> j_0} := \prod_{P \parallel M,\, \deg P > j_0} P$ its squarefree $j_0$-rough part.

\begin{lemma}[Rankin, squarefull, prime-band, and cross-GCD tails]
\label{lem:uniform-tails}
Let $q = 2^r$ \textup{(}$r \ge 1$\textup{)}, $d \ge 1$, $j_0 \ge 1$, and shifts $v^{(1)}, \dots, v^{(L_v)} \in \Fq[T]$.
Assume $\deg v^{(i)}<d$ in~(i)--(iii) \textup{(}where the two tail events count only $M\ne0$\textup{)}, and assume in~(iv) that the shifts have degree $<m$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Prime-band density:} For any $1 \le k_1 \le k_2 \le d$ and $M = F_1 + v^{(i)}$ with $F_1 \in \M_d(\Fq)$ \textup{(}or $F_1 \in V_d$\textup{)},
\[
\Pr\bigl[\exists\, P \mid M,\; k_1 \le \deg P \le k_2\bigr] \;\le\; \frac{k_2 - k_1 + 1}{k_1} \qquad (\text{when } \deg v^{(i)} < d).
\]
\item \emph{Squarefull tail:} For every $h_* \ge 1$, $\Pr[\deg \Ssqf(M) \ge h_*] \le (1-2^{-1/2})^{-2}q^{-h_*/2}$.
\item \emph{Rankin $j_0$-smooth tail:} Writing $\Sigma_{j_0}(M)$ for the product of primes $\deg P \le j_0$ dividing~$M$ with multiplicity, $\Pr[\deg \Sigma_{j_0}(M) \ge D_0] \le \exp(4j_0\sqrt q)\, q^{-D_0 / (2 j_0)}$ for every $D_0 \ge 1$.
\item \emph{Cross-pair GCD exceptional bound:} On $S_0 \times S_0$ ($S_0 = \M_m(\Fq)$ or $V_{m+1}$), the set of pairs $(y, y')$ sharing a large prime factor $\gcd(y + v^{(i)}, y' + v^{(i')})$ of degree $> j_0$ or $y = y'$ has density at most $q^{-\min(m, j_0)} \cdot L^2 (m + 1)^2$. In particular, taking $j_0 \ge 6 \log_q m$ makes the bad cross-pair density $O_{q, L}(m^{-4})$.
\end{enumerate}
\end{lemma}

\begin{proof}
For any prescribed divisor \(D\) with \(\deg D \le d\), divisibility by \(D\) occurs with probability \(q^{-\deg D}\) in a translate of \(\M_d(\Fq)\) or \(V_d\), so summing \(I_q(k) q^{-k} \le 1/k\) yields~(i). For the squarefull tail, every nonzero monic squarefull polynomial of degree~\(e\) can be written as \(A^2 B^3\); grouping by \(\deg B = j\) bounds the number of such polynomials by \(q^{e/2} \sum_{j \ge 0} q^{-j/2}\), and summing the divisibility probability over \(e \ge h_*\) proves~(ii).

For~(iii), set \(\alpha_0 = 1/(2 j_0)\). On \(M \neq 0\), the sum of \(q^{\alpha_0 \deg D}\) over all \(j_0\)-smooth monic divisors \(D \mid M\) majorizes \(q^{\alpha_0 \deg \Sigma_{j_0}(M)}\), and its expectation is at most \(\prod_{\deg P \le j_0} (1 - q^{-(1 - \alpha_0)\deg P})^{-1}\). Using \(-\log(1 - x) \le x/(1 - x)\), \(q^{\alpha_0 \deg P} \le \sqrt{q}\), and \(I_q(k) q^{-k} \le 1/k\), the logarithm of this Euler product is bounded by \(4 j_0 \sqrt{q}\), so Markov's inequality yields~(iii). Finally, in~(iv), we separate the diagonal and zero shifted components and sum \(q^{-2\deg P}\) over \(\deg P > j_0\) and the at most \(L^2\) shift pairs, noting that the degree hypothesis restricts every prime divisor of a nonzero component to degree at most~\(m\).
\end{proof}

We next record a purely combinatorial packing lemma, independent of sieve methods, which supplies the target modulus~\(Q_*\) and bin partition for the quadrant assembly of Section~\ref{sec:exp2-assembly}.

\begin{lemma}[Three-case selection and greedy bin packing]
\label{lem:3case-selector}
Fix integers $m \ge m_{\mathrm{box}} \ge 18$, $j_{\mathrm{top}} \ge 1$, $j_0 \le j_{\mathrm{top}}$ \textup{(}$j_{\mathrm{top}} \le m_{\mathrm{box}}$\textup{)}, and $M_{\mathrm{cnt}} \ge 1$. Let $\mathcal{S}$ be a finite set of monic irreducibles of degree $\le m$ satisfying:
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\sum_{P \in \mathcal{S}} \deg P \ge \frac{m_{\mathrm{box}} + 1}{2}$ and $\sum_{P \in \mathcal{S}} \deg P \le M_{\mathrm{cnt}}\, m$;
\item $\mathcal{S}$ avoids both $I_{\mathrm{top}} := [m_{\mathrm{box}} - j_{\mathrm{top}}, m]$ and $I_{\mathrm{mid}} := [\lfloor (m_{\mathrm{box}} - j_{\mathrm{top}})/2 \rfloor, \lfloor (m_{\mathrm{box}} + 1)/2 \rfloor]$.
\end{enumerate}
Then there exists a nonempty subset $\mathcal{T} \subseteq \mathcal{S}$ \textup{(}setting $Q_* := \prod_{P \in \mathcal{T}} P$\textup{)} such that
\[
\frac{m_{\mathrm{box}} + 1}{2} \;\le\; \deg Q_* \;<\; m_{\mathrm{box}}
\]
and one of three exhaustive cases holds:
\begin{itemize}[leftmargin=1.5em]
\item \textbf{Case~2 ($\omega(Q_*) = 1$):} $\mathcal{T} = \{P\}$ with $\deg P \le m_{\mathrm{box}} - j_{\mathrm{top}}$;
\item \textbf{Case~4 ($\omega(Q_*) = 2$):} $\mathcal{T} = \{P_1, P_2\}$ with $\deg Q_* \le m_{\mathrm{box}} - j_{\mathrm{top}}$;
\item \textbf{Case~3 (composite window):} $\frac{m_{\mathrm{box}} + 1}{2} \le \deg Q_* \le \frac{5}{6} m_{\mathrm{box}} + 1$.
\end{itemize}
Moreover, whenever $(2 M_{\mathrm{cnt}} + 1)(m - m_{\mathrm{box}} + j_0) \le m$, greedily packing $\mathcal{S} \setminus \mathcal{T}$ into bins $B_1, \dots, B_t$ of capacity $W := m_{\mathrm{box}} - j_0$ uses at most $t \le 2 M_{\mathrm{cnt}}$ bins.
\end{lemma}

\begin{proof}
If some $P \in \mathcal{S}$ has $\deg P \ge \frac{m_{\mathrm{box}} + 1}{2}$, exclusion of $I_{\mathrm{top}}$ forces $\deg P < m_{\mathrm{box}} - j_{\mathrm{top}}$ (Case~2). Otherwise every $P \in \mathcal{S}$ satisfies $\deg P \le \frac{m_{\mathrm{box}}}{2}$; excluding $I_{\mathrm{mid}}$ forces $\deg P < \lfloor (m_{\mathrm{box}} - j_{\mathrm{top}})/2 \rfloor$. If at least two primes $P_1, P_2 \in \mathcal{S}$ satisfy $\deg P_i > m_{\mathrm{box}}/3$, then $\mathcal{T} = \{P_1, P_2\}$ satisfies $\frac{2}{3} m_{\mathrm{box}} < \deg P_1 + \deg P_2 < m_{\mathrm{box}} - j_{\mathrm{top}}$ (Case~4). Finally, if at most one prime in $\mathcal{S}$ exceeds $m_{\mathrm{box}}/3$, iteratively accumulating primes from $\mathcal{S}$ (starting with that prime if present, followed by elements of degree $\le m_{\mathrm{box}}/3$) crosses $\frac{m_{\mathrm{box}} + 1}{2}$ before exceeding $\frac{5}{6} m_{\mathrm{box}} + 1$ (Case~3).

For greedy bin packing, avoiding \(I_{\mathrm{top}}\) guarantees that every \(P \in \mathcal{S} \setminus \mathcal{T}\) has \(\deg P \le m_{\mathrm{box}} - j_{\mathrm{top}} - 1 \le W\), while in first-fit packing any two consecutive bins \(B_k, B_{k+1}\) satisfy \(\deg B_k + \deg B_{k+1} > W = m_{\mathrm{box}} - j_0\). If \(t \ge 2 M_{\mathrm{cnt}} + 1\), then setting \(x := m - m_{\mathrm{box}} + j_0\) and pairing the first \(2 M_{\mathrm{cnt}}\) bins yields
\[
\sum_{P \in \mathcal{S} \setminus \mathcal{T}} \deg P \;>\; M_{\mathrm{cnt}} (m_{\mathrm{box}} - j_0) \;=\; M_{\mathrm{cnt}} m - M_{\mathrm{cnt}} x.
\]
Since \((2M_{\mathrm{cnt}}+1)x \le m\) implies \(2M_{\mathrm{cnt}} x \le m - x = m_{\mathrm{box}} - j_0 < m_{\mathrm{box}} + 1\), the right-hand side exceeds \(M_{\mathrm{cnt}} m - \frac{m_{\mathrm{box}}+1}{2}\), contradicting \(\sum_{P \in \mathcal{S} \setminus \mathcal{T}} \deg P \le M_{\mathrm{cnt}} m - \frac{m_{\mathrm{box}} + 1}{2}\); hence \(t \le 2 M_{\mathrm{cnt}}\).
\end{proof}

\subsection{\texorpdfstring{Arbitrary-Power Good-Fibre Decay and Top-Slice Exponent~$1$}{Arbitrary-Power Good-Fibre Decay and Top-Slice Exponent 1}}
\label{sec:arb-power-bounds}

\begin{proposition}[Arbitrary-power good-fibre decay and exponent-$1$ top slices]
\label{prop:top-slice-exp1}
Fix $q=2^r$ and $L$ distinct shifts.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For the good rows and good column pairs defined in Section~\ref{sec:even-odd-quadrant-setup}, the normalized row averages are $O_{q,\bfh,A}(m^{-A})$ for any fixed $A\ge1$, with the logarithmic cutoffs chosen in terms of $A$. The normalized good-column-pair inner sums are $O_{q,\bfh}(m^{-4})$. Both estimates hold uniformly with a Boolean twist of degree at most $2$.
\item The even top-slice bound~\eqref{eq:top-slice-exp1} holds for $1\le\kappa\le m/(20L)$.
\end{enumerate}
\end{proposition}

\begin{proof}
To prove~(i), set \(b = m_{\mathrm{box}}\). In all good boxes arising in Section~\ref{sec:even-odd-quadrant-setup}, we have \(b = m + O(\log m)\) and \(\deg R_{\mathrm{bad}} \le b/6\). Since each derivative modulus has degree \(m - O(\log m) = b - O(\log m)\) (losing at most one further degree upon dividing by~\(T\) in the dual case), the remaining simple primes in any modulus have total degree at least \(5b/6 - O(\log m)\), which exceeds \((b + 1)/2\) once \(m\) is sufficiently large. Moreover, every modulus has degree at most~\(m\), so the common widened bands of Section~\ref{sec:even-odd-quadrant-setup} cover the excluded bands of Lemma~\ref{lem:3case-selector} on every box; applying Lemma~\ref{lem:3case-selector} with ambient degree \(\max(m, b)\) and cutoffs \(j_0 = j \le j_{\mathrm{top}}\) gives \(t \le 2 L_{\mathrm{eff}}\), since \(\max(m, b) - b + j = O(\log m)\).

Now let \(A_0 = \max(A, 4)\), \(N_L = 2^{12L + 1}\), and \(W = 2 N_L L_{\mathrm{eff}}\), and choose \(j \ge \lceil (2 N_L A_0 + 3)\log_q m \rceil\) and \(j_{\mathrm{top}} \ge j\). Because there are at most \(L_{\mathrm{eff}} m\) prime factors and we have \(b - 2\deg R_{\mathrm{bad}} \ge 2b/3\) and \(b - \deg B_j \ge j\), the indicator, divisor, and stabilizer terms in~\eqref{eq:multifibre-vdc} are all \(O_{q,L}(m^{-2 N_L A_0})\). For the completion term, we have \(a \ge j_{\mathrm{top}}\) and \(W^\omega \le W^2\) in the one- and two-prime cases, whereas in the composite window \(a \ge b/6 - 1\) and \(\omega \le b/j\), so \(W^{1/j} \le q^{1/16}\) for large~\(m\) and hence \(W^\omega q^{-a} \le q^{1 - 5b/48}\). Taking the square root and then the \(2^{k_{\mathrm{st}}}\)-th root in~\eqref{eq:multifibre-vdc} proves~(i).

Turning to~(ii), write \(d = m - \kappa\) and fix a leading coefficient \(c \in \Fq^\times\) of~\(F_1\). For each \(F_1\) of degree~\(d\), Theorem~\ref{thm:doublefrob-phi} partitions the monic \(F_0\)-family into sub-boxes of width \(b = m - 2\kappa + 1\) on which \(\Phi^\infty\) is constant. Rescaling both Frobenius coordinates by~\(c^{-1}\) and the shifts by~\(c^{-2}\) leaves \(\mu\) invariant, preserves sub-box widths, and normalizes the derivative coordinate to be monic. Since the normalized absolute fibre mean lies in \([0, 1]\) and is bounded by the average of the absolute sub-box means, it suffices to bound each sub-box via~\eqref{eq:multifibre-vdc}.

Unlike the good-fibre bound of~(i)---which excludes prime bands of logarithmic width at a cost of \(O((\log m)/m)\) on a single slice---we must here average over the gap \(a = b - \deg Q_*\) to achieve \(O(\kappa/m)\). Put \(\widetilde{F}_1 = c^{-1} F_1\), so that for large~\(m\) the shifted moduli \(\widetilde{F}_1 + v\) are all monic of degree~\(d\) as \(v\) ranges over the distinct scaled shifts. Fix \(j_0, h_* \asymp_{q,L} \log m\) with sufficiently large implied constants and set \(D_0 = \lfloor m/(24L) \rfloor\).

We first bound the density of exceptional derivatives \(\widetilde{F}_1\). By Lemma~\ref{lem:uniform-tails}, the squarefull and smooth tails contribute \(O_{q,\bfh}(m^{-2})\); outside these tails, the modulus \(R_{\mathrm{bad}}\) absorbing shift primes, repeated prime powers, and small primes has degree at most \(b/6\). Likewise, the prime-band estimate shows that the event of some translate containing a prime of degree at least~\(b\) has density \(O_L\bigl(\sum_{b \le e \le d} e^{-1}\bigr) = O_L(\kappa/m)\). Next, we discard any \(\widetilde{F}_1\) for which two distinct translates \(\widetilde{F}_1 + v_1, \widetilde{F}_1 + v_2\) each possess a prime divisor of degree at least \(b - j_0\). Writing \(\widetilde{F}_1 + v_i = A_i P_i\), we have \(\deg A_i \le d_{\mathrm{cof}} := d - b + j_0 = \kappa - 1 + j_0\) and \(\gcd(A_1, A_2) \mid (v_1 + v_2)\); applying the two-linear-form polynomial Selberg sieve estimate (see Subsection~\ref{sec:formalization}) yields a density bound \(O_{q,v_1,v_2}\bigl((d_{\mathrm{cof}} + 1)^2/(d - 2 d_{\mathrm{cof}})^2\bigr) \ll_{q,\bfh} (\kappa + j_0)^2/m^2 \ll \kappa/m\) once \(2 d_{\mathrm{cof}} + 8 \le d\). Finally, fixing one translate \(\widetilde{F}_1 + v_0\), we discard the event that it contains two distinct primes of degrees \(e_1, e_2 > b/3\) with \(e_1 + e_2 \ge b\): for each pair \((e_1, e_2)\) the density is at most \(I_q(e_1) I_q(e_2) q^{-e_1 - e_2} \le (e_1 e_2)^{-1}\), and summing over \(O(m)\) pairs per total and at most \(d + 1 - b = \kappa\) totals again costs \(O_L(\kappa/m)\).

On every remaining derivative \(\widetilde{F}_1\), the eligible simple primes outside \(R_{\mathrm{bad}}\) have total degree at least \(d - b/6 > (b + 1)/2\) in each translate (since \(\kappa \le m/(20L)\)). If there exists an eligible prime of degree at least \(\lceil b/2 \rceil\), we take a largest such prime as~\(Q_*\); any other eligible prime of degree exceeding \(b - j_0\) would either create an excluded cross-translate pair or give two primes in one translate of total degree exceeding~\(d\), so all remaining primes fit individually into bins of capacity \(b - j_0\). If instead every eligible prime has degree below \(\lceil b/2 \rceil\), we choose \(Q_*\) within the fixed translate \(\widetilde{F}_1 + v_0\): when it has two eligible primes of degree exceeding \(b/3\), we take their product (whose degree is less than~\(b\) by the excluded same-translate event), and otherwise we start with the single prime of degree exceeding \(b/3\) if present and accumulate smaller primes until the degree first reaches \(\lceil b/2 \rceil\), obtaining \(\deg Q_* \le 5b/6 + 1\). In all cases the individual bin capacity holds automatically.

Since the combined degree of \(Q_*\) and the remaining primes is at most \(L m\) and \((2L + 1)(m - b + j_0) \le m\) for large~\(m\), the greedy packing argument of Lemma~\ref{lem:3case-selector} uses at most \(2L\) bins, so \(k_{\mathrm{st}} \le 6L + 1\). In~\eqref{eq:multifibre-vdc}, the cutoffs and \(b - 2\deg R_{\mathrm{bad}} \ge 2b/3\) force every error term involving \(j_0\) or \(b - 2\deg R_{\mathrm{bad}}\) to be \(O_{q,L}(m^{-2})\) after taking roots. When \(Q_*\) is a product of one or two primes with gap \(a = b - \deg Q_*\), the remaining term is \(O_{q,L}(q^{-a/2^{6L + 2}})\); in the accumulated-prime case, \(a \ge b/6 - 1\) and \(\omega(Q_*) \le b/j_0\), giving exponential decay in~\(b\). For each fixed gap~\(a\), both the one-prime event and the two-prime event (summing \((e_1 e_2)^{-1}\) over the \(O(m)\) pairs of total \(b - a\) with \(e_1, e_2 > b/3\)) have density \(O_L(1/m)\), so summing against \(q^{-a/2^{6L+2}}\) contributes \(O_{q,L}(1/m)\). Combining this with the \(O_{q,\bfh}(\kappa/m)\) exceptional-derivative bound and averaging uniformly over the \(q - 1\) leading-coefficient classes yields~\eqref{eq:top-slice-exp1}.
\end{proof}

\section{\texorpdfstring{Proof of Theorem~\ref{thm:main-exp2}: Quadrant $L^2$ Assembly, Prime-Fibre Averages, and the Gowers $U^2$ Norm}{Proof of Theorem 1.1: Quadrant L2 Assembly, Prime-Fibre Averages, and the Gowers U2 Norm}}
\label{sec:exp2-assembly}

We now combine the arbitrary-power good-fibre decay of Section~\ref{sec:vdc-packing} with $T$-duality in a $2 \times 2$ quadrant $L^2$ framework to prove all three parts of Theorem~\ref{thm:main-exp2}.

\subsection{\texorpdfstring{Abstract $2 \times 2$ Quadrant $L^1$ Splitting and Prime-Fibre Inequality}{Abstract 2x2 Quadrant L1 Splitting and Prime-Fibre Inequality}}
\label{sec:quadrant-abstract}

Let $S_1$ and $S_0$ be finite nonempty sets and let $M \colon S_1 \times S_0 \to [-1, 1]$ be any signed kernel (for our application, $M(x, y) := f_{\bfh}(F(x, y)) (-1)^{\Phi(F(x, y))}$). Fix exceptional sets $E_1 \subseteq S_1$ (``bad rows'') and $E_0 \subseteq S_0$ (``bad columns''), with densities
\[
\varrho_1 \;:=\; \frac{|E_1|}{|S_1|}, \qquad \varrho_0 \;:=\; \frac{|E_0|}{|S_0|}.
\]
Define the normalized Gram $L^2$ average over the good columns $S_0 \setminus E_0$:
\[
\begin{aligned}
\Gram(S_0 \setminus E_0)
&\;:=\; \frac{1}{|S_1|\, |S_0|^2} \sum_{x \in S_1} \left(\sum_{y \in S_0 \setminus E_0} M(x, y)\right)^{\!2} \\
&\;=\; \frac{1}{|S_0|^2} \sum_{y, y' \in S_0 \setminus E_0} \left(\frac{1}{|S_1|} \sum_{x \in S_1} M(x, y) M(x, y')\right).
\end{aligned}
\]

\begin{lemma}[$2 \times 2$ quadrant $L^1$ inequality and prime-fibre $L^2$ bound]
\label{lem:quadrant-abstract}
For any nonempty finite sets $S_1, S_0$, subsets $E_1 \subseteq S_1$, $E_0 \subseteq S_0$, and kernel $M \colon S_1 \times S_0 \to [-1, 1]$:
\begin{enumerate}[label=\textup{(\roman*)}]
\item The full $L^1$ row-sum average satisfies
\begin{equation}
\label{eq:quadrant-l1}
\frac{1}{|S_1|\, |S_0|} \sum_{x \in S_1} \left|\sum_{y \in S_0} M(x, y)\right|
\;\le\; \frac{1}{|S_1|\, |S_0|} \sum_{x \in S_1 \setminus E_1} \left|\sum_{y \in S_0} M(x, y)\right|
\;+\; \varrho_1 \varrho_0
\;+\; \sqrt{\varrho_1 \cdot \Gram(S_0 \setminus E_0)}.
\end{equation}
\item For any nonempty subset $\mathcal{P} \subseteq S_1$ \textup{(}such as $\cI_m(\Fq) \subseteq \M_m(\Fq)$\textup{)},
\begin{equation}
\label{eq:prime-fibre-l2}
\frac{1}{|\mathcal{P}|\, |S_0|} \sum_{x \in \mathcal{P}} \left|\sum_{y \in S_0} M(x, y)\right|
\;\le\; \varrho_0 \;+\; \sqrt{\frac{|S_1|}{|\mathcal{P}|} \cdot \Gram(S_0 \setminus E_0)}.
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), split the outer sum over $x \in S_1$ into $x \in S_1 \setminus E_1$ and $x \in E_1$. For each $x \in E_1$, splitting the inner sum into $y \in E_0$ (bounded trivially by $|E_0|$) and $y \in S_0 \setminus E_0$ gives
\[
\frac{1}{|S_1|\, |S_0|} \sum_{x \in E_1} \left|\sum_{y \in S_0} M(x, y)\right|
\;\le\; \varrho_1 \varrho_0 + \frac{1}{|S_1|\, |S_0|} \sum_{x \in S_1} \mathbf{1}_{x \in E_1} \left|\sum_{y \in S_0 \setminus E_0} M(x, y)\right|.
\]
Applying Cauchy--Schwarz in $x \in S_1$ to the second term yields $\sqrt{\varrho_1 \cdot \Gram(S_0 \setminus E_0)}$, proving~\eqref{eq:quadrant-l1}.

For~(ii), similarly splitting the $y$-sum over $E_0$ and $S_0 \setminus E_0$ gives the trivial $\varrho_0$ bound on $E_0$, while Cauchy--Schwarz over $x \in \mathcal{P}$ followed by enlarging $\sum_{x \in \mathcal{P}}$ to $\sum_{x \in S_1}$ yields
\[
\begin{aligned}
\frac{1}{|\mathcal{P}|\, |S_0|} \sum_{x \in \mathcal{P}} \left|\sum_{y \in S_0 \setminus E_0} M(x, y)\right|
&\;\le\; \left(\frac{1}{|\mathcal{P}|\, |S_0|^2} \sum_{x \in \mathcal{P}} \left(\sum_{y \in S_0 \setminus E_0} M(x, y)\right)^{\!2}\right)^{\!1/2} \\
&\;\le\; \sqrt{\frac{|S_1|}{|\mathcal{P}|} \cdot \Gram(S_0 \setminus E_0)},
\end{aligned}
\]
proving~\eqref{eq:prime-fibre-l2}.
\end{proof}

\subsection{Setup for Even and Odd Degrees and Row/Column Exceptional Densities}
\label{sec:even-odd-quadrant-setup}

Fix \(n \ge 2\) and set \(m = \lfloor n/2 \rfloor\); by enlarging the implied constants if necessary, we may assume throughout this section that \(m\) is sufficiently large. We take \((S_1, S_0) = (\M_m(\Fq), V_{m+1})\) when \(n = 2m+1\) is odd, and \((S_1, S_0) = (V_m, \M_m(\Fq))\) when \(n = 2m\) is even, using the common kernel \(F(x, y) = y^2 + T x^2\) in both parities.

Set \(\kappa_0 = \lceil 4\log_q m \rceil\), \(h_* = 4(\lceil \log_q m \rceil + 1)\), and \(D_0 = \lfloor m/(32L) \rfloor\), and let \(j, j_{\mathrm{top}}\) (with \(j_{\mathrm{top}} \ge j\)) be the logarithmic cutoffs from Proposition~\ref{prop:top-slice-exp1}(i). We introduce the common widened prime-degree bands
\[
 I_{\mathrm{top}}=[m-2\kappa_0-j_{\mathrm{top}},m],\qquad
 I_{\mathrm{mid}}=[\lfloor(m-2\kappa_0-j_{\mathrm{top}})/2\rfloor,\lfloor(m+2)/2\rfloor].
\]
We declare a row \(x \in S_1\) to be \emph{bad} if either \(x = 0\) or \(\deg x < m - \kappa_0\), or if at least one translate \(x + v_j\) has an irreducible divisor in \(I_{\mathrm{top}} \cup I_{\mathrm{mid}}\), a squarefull part of degree exceeding~\(h_*\), or a \(j\)-smooth part of degree exceeding~\(D_0\). Columns \(y \in S_0\) are classified by the same conditions applied to \(y + u_j\), with degree-drop threshold \(m + 1 - \kappa_0\) in odd total degree and no degree-drop condition on the monic set \(S_0 = \M_m(\Fq)\) in even total degree. Let \(E_1 \subseteq S_1\) and \(E_0 \subseteq S_0\) denote the resulting exceptional sets.

On every good row \(x \in S_1 \setminus E_1\), the infinity phase \(\Phi^\infty\) is constant across the full inner box of dimension \(m + 1\) when \(n\) is odd; when \(n\) is even, fixing the leading coefficient of~\(x\) and applying Theorem~\ref{thm:doublefrob-phi} makes \(\Phi^\infty\) constant on balanced sub-boxes of dimension \(m - 2\kappa + 1\) (where \(1 \le \kappa \le \kappa_0\)). For \(m\) sufficiently large, the bad shift factors, repeated prime powers, and smooth parts contribute total degree at most \(\deg B_{\mathrm{bad}} + L(h_* + D_0) \le b/6\), while the widened bands \(I_{\mathrm{top}}, I_{\mathrm{mid}}\) cover the excluded bands of Lemma~\ref{lem:3case-selector} on every such box. Because dividing a nonmonic derivative by its leading coefficient leaves degrees and prime-factor tests unchanged, Proposition~\ref{prop:top-slice-exp1}(i) supplies the required good-row decay.

To estimate the densities of \(E_1\) and \(E_0\), note that the degree-drop event has density \(O(q^{-\kappa_0})\), while both \(I_{\mathrm{top}}\) and \(I_{\mathrm{mid}}\) have width \(O_{q,\bfh,A}(\log m)\) at degrees of order~\(m\), contributing density \(O_{q,\bfh,A}((\log m)/m)\) by Lemma~\ref{lem:uniform-tails}(i). The squarefull tail has density \(O_q(m^{-2})\), and since \(D_0 \asymp_L m\) and \(j \asymp_{L,A} \log m\), the Rankin bound gives \(O_{q,L,A,A'}(m^{-A'})\) for any fixed \(A' > 0\). Specializing to \(A = 3\) yields
\begin{equation}
\label{eq:delta-logm-m}
\varrho_1=\frac{|E_1|}{|S_1|}\ll_{q,\bfh}\frac{\log m}{m},
\qquad
\varrho_0=\frac{|E_0|}{|S_0|}\ll_{q,\bfh}\frac{\log m}{m}.
\end{equation}

\subsection{\texorpdfstring{Step-2 $T$-Dual $\Gram$ Bound}{Step-2 T-Dual Gram Bound}}
\label{sec:step2-gram}

Expanding the square in \(\Gram(S_0 \setminus E_0)\), we set \(D_{\mathrm{cr}} = \lceil 4\log_q m \rceil\) and call a pair \((y, y') \in (S_0 \setminus E_0)^2\) \emph{good} if
\[
 \deg\gcd(y+u_i,y'+u_j)\le D_{\mathrm{cr}}\qquad(1\le i,j\le L).
\]
For any fixed pair of indices \((i, j)\), each monic common divisor \(D\) of degree \(e > D_{\mathrm{cr}}\) imposes independent conditions of density \(q^{-e}\) on \(y\) and \(y'\); since the translates on good columns are nonzero, we have \(e \le m\), and summing over the \(q^e\) choices of \(D\) shows that the discarded pairs occupy a fraction at most \(L^2 \sum_{e > D_{\mathrm{cr}}} q^{-e} = O_{q,L}(m^{-4})\) of \(S_0^2\) (which includes the diagonal \(y = y'\) once \(m\) is large).

On each remaining good pair \((y, y')\), the inner product over \(x\) consists of \(2L\) factors \(\mu(G^2 + T H^2)\) with \(G = y + u_j\) or \(y' + u_j\) and \(H = x + v_j\). Fixing the constant term \(x(0)\) first, we observe that the entire block vanishes whenever some factor has both \(T \mid G\) and \(T \mid H\); otherwise we apply the Type~\(\sharp\) or Type~\(*\) \(T\)-duality identity of Proposition~\ref{prop:tdual-local-invariance} according as the resulting derivative modulus is \(G\) or \(G/T\). When \(n = 2m\) is even, \(x\) varies as \(x_0 + T N(z)\) with \(z\) ranging over a balanced box of dimension \(m - 1\), so both transformed polynomials have odd degree (with derivative degrees \(m\) in Type~\(\sharp\) and \(m - 1\) in Type~\(*\)) and constant infinity signs.

When \(n = 2m+1\) is odd, we first group good columns by their nonzero leading coefficient \(c \in \Fq^\times\) and restrict to pairs \((y, y')\) within a single group. Setting \(\kappa_{\max} = \max(m + 1 - \deg y, m + 1 - \deg y')\), we freeze the top coefficients of the monic variable \(x\) modulo \(V_{m - 2\kappa_{\max} + 1}\), so that \(x = x_0 + T N(z)\) with \(z\) in a box of dimension \(m - 2\kappa_{\max}\). After normalizing by \(c^{-2}\) to make the derivative moduli monic, the even-degree first component has degree \(m + 1\) (with derivative degree \(\deg G\)) in Type~\(\sharp\) and degree \(m\) (with derivative degree \(\deg G - 1\)) in Type~\(*\), so in either case the codimension parameter in Theorem~\ref{thm:doublefrob-phi} is \(m + 1 - \deg G \le \kappa_{\max}\). Freezing the top coefficients therefore keeps the infinity signs constant, while the linear parts on the box agree with the maps of Proposition~\ref{prop:tdual-local-invariance}. Moreover, any quadratic twist in the Gram product collapses to a phase of degree at most \(1\) in \(x\), because the two arguments differ by the fixed polynomial \((y + y')^2\).

In both parities, once \(m\) is sufficiently large, the bad modulus has degree at most
\[
 1+\deg B_{\mathrm{dual}}+L^2D_{\mathrm{cr}}+2L h_*+2L D_0\le b/6,
\]
where \(B_{\mathrm{dual}}\) is the fixed product of differences of distinct derivative shifts in a column and distinct value shifts within each group (the analogue of \(B_{\mathrm{bad}}\) with Frobenius coordinates swapped), the term \(1\) accounts for the factor \(T\) removed in Type~\(*\), and \(L^2 D_{\mathrm{cr}}\) absorbs all cross-column greatest common divisors. Because the remaining prime divisors retain the same multiplicities and degrees before and after any division by~\(T\), Proposition~\ref{prop:top-slice-exp1}(i) bounds the normalized inner average for every good pair by \(O_{q,\bfh}(m^{-4})\), while the discarded pairs contribute at most \(O_{q,L}(m^{-4})\) trivially since \(|M(x, y)| \le 1\).

Finally, in odd total degree, writing \(S_c(x)\) for the sum over good columns of leading coefficient~\(c\), Cauchy--Schwarz gives \(\bigl|\sum_c S_c(x)\bigr|^2 \le (q - 1) \sum_c |S_c(x)|^2\), reducing the full Gram sum to same-coefficient pairs with the original normalization \(|S_1|\,|S_0|^2\). Consequently,
\begin{equation}
\label{eq:gram-m4}
\Gram(S_0\setminus E_0)\ll_{q,\bfh}m^{-4}.
\end{equation}

\subsection{Completion of Theorem~\ref{thm:main-exp2}(i)--(iii)}
\label{sec:complete-main-exp2}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main-exp2}}]
To prove~(i), note that Proposition~\ref{prop:top-slice-exp1}(i) with \(A = 3\) bounds the good-row contribution over \(x \in S_1 \setminus E_1\) by \(O_{q,\bfh}(m^{-3})\). Substituting this estimate together with~\eqref{eq:delta-logm-m} and~\eqref{eq:gram-m4} into Lemma~\ref{lem:quadrant-abstract}(i) yields, in both parities \(n = 2m+1\) and \(n = 2m\),
\[
\frac{1}{|S_1|\, |S_0|} \sum_{x \in S_1} \left|\sum_{y \in S_0} M(x, y)\right|
\;\ll_{q,\bfh}\; m^{-3} \;+\; \left(\frac{\log m}{m}\right)^2 \;+\; \sqrt{\frac{\log m}{m} \cdot m^{-4}}
\;\ll_{q,\bfh}\; \frac{(\log m)^2}{m^2},
\]
which gives~\eqref{eq:main-exp2} since \(|S_1|\,|S_0| = q^n\).

For~(ii), let \(n = 2m+1\) (\(m \ge 2\)) and apply Lemma~\ref{lem:quadrant-abstract}(ii) with \(\mathcal{P} = \cI_m(\Fq) \subset S_1 = \M_m(\Fq)\). By the elementary identity \(q^m = \sum_{d \mid m} d I_q(d)\), we have \(I_q(m) \ge q^m/(2m)\): indeed, for \(m \ge 4\) the proper-divisor terms sum to at most \(\sum_{d \le \lfloor m/2 \rfloor} q^d \le \frac{q}{q-1} q^{m/2} \le 2 q^{m/2} \le q^m/2\), while \(m = 2, 3\) follow directly from \(I_q(2) = (q^2 - q)/2\) and \(I_q(3) = (q^3 - q)/3\). Thus \(|S_1|/|\mathcal{P}| = q^m / I_q(m) \le 2m\), and substituting~\eqref{eq:delta-logm-m} and~\eqref{eq:gram-m4} into~\eqref{eq:prime-fibre-l2} gives
\[
\frac{1}{I_q(m)} \sum_{P \in \cI_m(\Fq)} \frac{1}{q^{m+1}} \left|\sum_{F_0 \in V_{m+1}} f_{\bfh}(F_0^2 + T P^2)\right|
\;\ll_{q,\bfh}\; \frac{\log m}{m} + \sqrt{2m \cdot m^{-4}}
\;\ll_{q,\bfh}\; \frac{\log m}{m},
\]
establishing~\eqref{eq:main-prime-fibre}.

Finally, for~(iii), because the entire argument above holds uniformly over all Boolean phases \(\Phi\) of ANF degree \(\dANF(\Phi) \le 2\), we obtain both the quadratic-ANF estimate and the global Walsh \(L^\infty\) bound in~\eqref{eq:main-quad-walsh} (since additive characters \(\gamma\) have ANF degree at most~\(1\)). Identifying \(V_n\) with \(\M_n(\Fq)\) via \(x \mapsto T^n + x\) and setting \(f_{\bfh,n}(x) = f_{\bfh}(T^n + x)\), the discrete Walsh--Fourier Parseval identity on~\(V_n\) gives
\[
\bigl\|f_{\bfh,n}\bigr\|_{U^2(V_n)}^4
\;=\; \sum_{\gamma \in \widehat{V_n}} \bigl|\widehat{f_{\bfh,n}}(\gamma)\bigr|^4
\;\le\; \left(\sup_{\gamma \in \widehat{V_n}} \bigl|\widehat{f_{\bfh,n}}(\gamma)\bigr|\right)^2 \sum_{\gamma \in \widehat{V_n}} \bigl|\widehat{f_{\bfh,n}}(\gamma)\bigr|^2.
\]
Here \(\sum_{\gamma \in \widehat{V_n}} |\widehat{f_{\bfh,n}}(\gamma)|^2 = \E_{x \in V_n}[f_{\bfh,n}(x)^2] \le 1\) by Parseval's identity, and every character \(\gamma \in \widehat{V_n}\) extends to an additive homomorphism \(\Fq[T] \to \Ftwo\) whose restriction to \(T^n + V_n\) differs from~\(\gamma\) only by the constant sign \((-1)^{\gamma(T^n)}\). Taking fourth roots yields \(\|f_{\bfh,n}\|_{U^2(V_n)} \ll_{q,\bfh} (\log n)/n\), proving~\eqref{eq:main-u2}.
\end{proof}

\section{\texorpdfstring{Exponential Saving on Derivative-Bounded $2s$-Cosets and Rademacher Moments}{Exponential Saving on Derivative-Bounded 2s-Cosets and Rademacher Moments}}
\label{sec:even-cosets}

In this section we prove Theorem~\ref{thm:2s-chowla} and Corollary~\ref{cor:rademacher}. We show how, on the derivative-bounded coset families $\cF_{m, d}(\Fq)$ and $\cF_{m, d}^{\mathrm{odd}}(\Fq)$, the even products $\prod_{j=1}^{2s} \mu(F + h_j^2)$ eliminate $\Phi^\infty$, and how Dickson's theorem on quadratic character sums then gives exponential decay in~$m$.

\subsection{\texorpdfstring{Witt--Hensel $2s$-Point Quadratic Collapse and Dickson's Theorem}{Witt-Hensel 2s-Point Quadratic Collapse and Dickson's Theorem}}
\label{sec:witt-collapse}

Let $F_1=aS,\ a\in\Fq^\times,\ S\in\M_{d_1}(\Fq)$ ($d_1 \ge 1$) with canonical factorization $S=M_1 \Ssqf$ ($M_1$ monic squarefree, $\Ssqf$ monic squarefull), let $\bfh = (h_1, \dots, h_L) \in \Fq[T]^L$ be pairwise distinct ($H_{\max}(\bfh) := \max_j \deg h_j$, $\Delta(\bfh) := \prod_{i < j} (h_i + h_j) \neq 0$), and put $M_0(\bfh) := \prod_{P \mid M_1,\, P \nmid \Delta(\bfh)} P$, $G_0(\bfh) := \gcd(M_1, \Delta(\bfh))$. For $R \in \Fq[T]$ with $\gcd(\prod_{j=1}^L (R + h_j), F_1) = 1$ and $Q \in \M_\kappa(\Fq)$ ($\kappa \ge 1$), write $F_Q := (R+SQ)^2 + T F_1^2 \in \M_{2(d_1 + \kappa)}(\Fq)$.

\begin{theorem}[Universal $2s$-point quadratic collapse and partial-fraction bound]
\label{thm:collapse}
Assume $1 \le \kappa \le d_1 - H_{\max}(\bfh)$ and $d_1 + \kappa > \max_j \deg(R + h_j)$ \textup{(}automatic when $\deg R < d_1$\textup{)}.
\begin{enumerate}[label=\textup{(\roman*)}]
\item \emph{Parity dichotomy:} Writing $\Tr_{\Fq/\Ftwo}(\aAS(F_Q + h_j^2)) \equiv \Phi^\infty_{F_1, R}(Q) + \Psi_{F_1, R + h_j}(Q) \pmod{2}$, for even $L = 2s$ the infinity-place phase $\Phi^\infty_{F_1, R}(Q)$ cancels identically, leaving an $\Ftwo$-quadratic function $\Delta_{F_1, R, \bfh}(Q) := \sum_{j=1}^{2s} \Psi_{F_1, R + h_j}(Q)$ on $V_\kappa$ with polar alternating $\Ftwo$-bilinear form
\begin{equation}
\label{eq:polar-form}
\begin{aligned}
B_{F_1, R, \bfh}(U, V) &\;=\; \Tr_{\Fq/\Ftwo}\!\left[\Tr_{\Fq[T]/(M_1)/\Fq}\!\left(a^{-2}M_1' \Ssqf\, \varpi_{\bfh}(R)\, (U V^2 + U^2 V)\right)\right], \\
\varpi_{\bfh}(R) &\;:=\; \sum_{j=1}^{2s} (R + h_j)^{-1}.
\end{aligned}
\end{equation}
\item \emph{Partial-fraction root-count bound:} For every $P \mid M_0(\bfh)$ with $E_P := \Fq[T]/(P)$, we have $M_1' \Ssqf \not\equiv 0 \pmod{P}$; for every $c \in E_P^\times$, the equation $M_1' \Ssqf \varpi_{\bfh}(R) \equiv c \pmod{P}$ has at most $2s$ solutions $R \in E_P \setminus \{\bar{h}_1, \dots, \bar{h}_{2s}\}$, and for $c = 0$ at most $2s - 2$ solutions.
\end{enumerate}
\end{theorem}

\begin{proof}
Part~(i) follows from the single-point phase formula of Theorem~\ref{thm:double-frob}. Writing \(F_1 = a S\) with \(S = M_1 \Ssqf\) monic and setting \(F_0 = R + h_j + S Q\) for the \(j\)-th shift, the degree hypothesis ensures that the infinity phase is independent of~\(j\). At any simple prime \(P \parallel S\), decomposing \(S = S_0^2 + T S_1^2\) shows that the shift \(S Q\) changes the second split coordinate of \(F_0\) by \(S_1 \sqrt{Q \bmod P}\) modulo~\(P\), while the pole coordinate remains fixed at \(\sqrt{R + h_j \bmod P}\) and \(D = \sqrt{a}\, S_1\). After squaring inside the trace, the cubic term of the pure-cube phase~\eqref{eq:pure-cube} is therefore \(a^{-2} S' Q^3/(R + h_j)\), and all lower-order terms are \(\Ftwo\)-affine in~\(Q\).

At a repeated prime \(P^e \parallel S\), write \(U_0 = R + h_j\) and \(W = S Q\). In the residue term over \(F_1^2\), we expand the numerator modulo \(P^{2e}\) using \((U_0 + W)^{-1} \equiv U_0^{-1} + W U_0^{-2} \pmod{P^{2e}}\). Because \(v_P(W') \ge e - 1\) (and \(P^2 \mid W'\) when \(e = 2\)), the cubic term \((W')^3\) vanishes modulo \(P^{2e}\); in the product with \(W U_0^{-2}\), the term involving \(W W'\) is affine modulo \(P^{2e}\) (since \(W W' \equiv S S' Q^2 \pmod{P^{2e}}\)) while terms involving \(W(W')^2\) or higher powers vanish. Meanwhile, the term over \(F_1\) uses \((U_0 + W)^{-2} \equiv U_0^{-2} \pmod{P^e}\). Hence repeated primes contribute only \(\Ftwo\)-affine terms. Summing over \(2s\) shifts cancels the common infinity phase, and polarizing \(Q^3\) using \(S' \equiv M_1' \Ssqf \pmod{M_1}\) yields~\eqref{eq:polar-form}.

For~(ii), write \(\varpi_{\bfh}(Z) = N_{\bfh}(Z)/D_{\bfh}(Z)\) with \(D_{\bfh}(Z) = \prod_j (Z + \bar h_j)\) and \(N_{\bfh}(Z) = \sum_j \prod_{i \neq j} (Z + \bar h_i)\). Since \(N_{\bfh}(\bar h_1) \neq 0\) at every \(P \mid M_0(\bfh)\), the polynomial \(M_1' \Ssqf N_{\bfh} - c D_{\bfh}\) is nonzero; its degree is at most \(2s\), dropping to at most \(2s - 2\) when \(c = 0\) because \(2s = 0\) in characteristic~\(2\).
\end{proof}

By Dickson's theorem~\cite{Dickson1901}, any $\Ftwo$-quadratic function $q_0 \colon V \to \Ftwo$ on a finite $\Ftwo$-vector space $V$ with polar alternating form $B(u, v) := q_0(u + v) + q_0(u) + q_0(v) + q_0(0)$ has even symplectic rank $2\rho = \dim_{\Ftwo}(V) - \dim_{\Ftwo}(\ker B)$, and choosing a symplectic basis on $V / \ker B$ yields $|\sum_{x \in V} (-1)^{q_0(x)}| \in \{0, \sqrt{|V| \cdot |\ker B|}\}$. Moreover, adding any $\Ftwo$-linear twist $\ell \colon V \to \Ftwo$ preserves the polar form $B$, so
\begin{equation}
\label{eq:dickson-twist}
\left|\sum_{x \in V} (-1)^{q_0(x) + \ell(x)}\right| \;\le\; \sqrt{|V|\, |\ker B|}
\qquad \text{for every $\Ftwo$-linear $\ell \colon V \to \Ftwo$}.
\end{equation}

\subsection{Extended Kernel-Moment and Real-Exponent Divisor Bounds}
\label{sec:kernel-moment}

Let $M_0 \in \Fq[T]$ be monic squarefree of degree $d_0 \ge 1$ and set $A_0 := \Fq[T]/(M_0) \cong \prod_{P \mid M_0} E_P$. For any $c \in A_0$ (including non-units arising when $\varpi_{\bfh}(R) \equiv 0 \pmod{P}$ for $s \ge 2$), define $B_c(U, V) := \Tr_{A_0/\Ftwo}(c(U V^2 + U^2 V))$ on $V_\kappa$. Since Frobenius $x \mapsto x^2$ preserves $\Tr_{A_0/\Ftwo}$ and $V_\kappa^\perp = \{Z \in A_0 : (M_0' Z \bmod M_0) \in V_{d_0 - \kappa}\}$ for $1 \le \kappa \le d_0$, we have
\begin{equation}
\label{eq:kernel-star}
U \in \ker(B_c|_{V_\kappa}) \;\iff\; \exists\, Z \in V_{d_0 - \kappa} \text{ such that } (M_0')^2(c U + c^2 U^4) \equiv Z^2 \pmod{M_0}.
\end{equation}

\begin{lemma}[Extended all-$c \in A_0$ kernel-moment bound and divisor moment]
\label{lem:kernel-and-divisor}
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every monic squarefree $M_0 \in \Fq[T]$ of degree $d_0 \ge 1$ and every $1 \le \kappa \le d_0$,
\[
\frac{1}{q^{d_0}} \sum_{c \in A_0} \bigl|\ker(B_c|_{V_\kappa})\bigr| \;\le\; 1 + 3^{\omega(M_0)}.
\]
\item For every real $A \ge 1$ and integer $d' \ge 0$, $\sum_{F_1 \in \M_{d'}(\Fq)} A^{\omega(F_1)} \le \binom{d' + A - 1}{d'} q^{d'} \ll_A (d' + 1)^{A - 1} q^{d'}$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(i), isolate $U = 0$ (contributing $q^{d_0}$ to $\sum_{c \in A_0} |\ker|$). For nonzero $U \in V_\kappa$ with $g_U := \gcd(U, M_0)$ of degree $e < \kappa \le d_0$,~\eqref{eq:kernel-star} forces $g_U \mid Z$, leaving $q^{\max(0, d_0 - \kappa - e)}$ choices of $Z \in V_{d_0 - \kappa}$. For each valid~$Z$, $c \bmod P$ has $q^{\deg P}$ choices when $P \mid g_U$ and at most~$2$ solutions to the nondegenerate quadratic $(M_0')^2 U^4 c^2 + (M_0')^2 U c + Z^2 \equiv 0 \pmod{P}$ when $P \mid (M_0 / g_U)$. Counting at most $q^{\kappa - e}$ nonzero $U$ divisible by $g \mid M_0$ ($\deg g = e < \kappa$) and noting $q^{\kappa - e} q^e q^{\max(0, d_0 - \kappa - e)} = q^{\max(\kappa, d_0 - e)} \le q^{d_0}$ sums over $g \mid M_0$ to $\sum_{g \mid M_0} 2^{\omega(M_0/g)} q^{d_0} = 3^{\omega(M_0)} q^{d_0}$. For~(ii), $\binom{A + e - 1}{e} \ge A$ for all $A \ge 1$, $e \ge 1$, so comparing coefficients of $\prod_P (1 + \sum_{e \ge 1} A u^{e \deg P}) \preceq (1 - q u)^{-A}$ yields the bound.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:2s-chowla} and Corollary~\ref{cor:rademacher}}
\label{sec:proof-2s-rademacher}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:2s-chowla}}]
On each nonzero derivative fibre write \(d' = \deg F_1\), distinguishing the fibre codimension \(\kappa' = m - d'\) from the family cutoff \(\kappa = m - d\). Assuming \(m > H_{\max}(\bfh)\), the zero fibre \(F_1 = 0\) makes no contribution. Grouping fibres by their leading coefficient \(a \in \Fq^\times\), we write \(F_1 = a S\) and \(F_0 = R + S Q\) with \(Q \in \M_{\kappa'}(\Fq)\), noting that the nonzero factor \(a^{-2}\) in~\eqref{eq:polar-form} does not affect the root-count bound of Theorem~\ref{thm:collapse}(ii). We split the nonzero fibres into three regimes:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item When \(d' < (m + H_{\max})/2\), summing the trivial bound over the lower-degree slices contributes \(O_{q,\bfh}(q^{-(m/2 - \kappa)})\) to the normalized cumulative average.
\item Otherwise, if \(d_0 = \deg M_0 < \kappa'\), then \(\deg \Ssqf > 2d' - m - \deg\Delta(\bfh)\). Summing the bound \((e + 1) q^{\lfloor e/2 \rfloor} q^{d' - e}\) over the degree~\(e\) of the squarefull part leaves at most \(O_{q,\bfh}(m q^{m/2})\) derivatives at each fixed~\(d'\), contributing at most \(O_{q,\bfh,s}(m^2 q^{-(m/2 - \kappa)})\) both in the cumulative family and on any single slice \(d' = d\).
\item In the remaining case we have \(\kappa' \le d' - H_{\max}\) and \(\kappa' \le d_0\). Applying~\eqref{eq:dickson-twist} and Cauchy--Schwarz over \(R \bmod M_0\), and noting that the part of the polar form at primes of \(\gcd(M_1, \Delta(\bfh))\) has rank at most \(r \deg\Delta(\bfh)\), Theorem~\ref{thm:collapse}(ii) and Lemma~\ref{lem:kernel-and-divisor}(i) bound the sum of absolute coset sums at a fixed \(F_1\) by
\[
 q^{\deg\Delta(\bfh)/2+d'-d_0+\kappa'/2}\,q^{d_0/2}
 \sqrt{(2s)^{\omega(M_0)}q^{d_0}(1+3^{\omega(M_0)})}
 \ll_{q,\bfh,s}(\sqrt{6s})^{\omega(F_1)}q^{d'+\kappa'/2}.
\]
Summing over all \(F_1\) of degree \(d'\) via Lemma~\ref{lem:kernel-and-divisor}(ii) and dividing by the slice size \(q^m(q - 1)q^{d'}\) gives \(O_{q,\bfh,s}(m^{\sqrt{6s} - 1} q^{-\kappa'/2})\); weighting across slices with \(q^{-\kappa'/2} \le q^{-\kappa/2}\) yields the same bound for the cumulative family.
\end{enumerate}
Combining the three regimes proves the two-term bound of~(ii) and the cumulative estimate of~(i), since \(\kappa \le m/3\) implies \(\kappa - m/2 \le -\kappa/2\), and setting \(d = \lfloor \theta m \rfloor\) yields the exponent \(\delta(\theta)\).

To deduce the odd-shift dual~(iii), note that the fibre \(F_0 = 0\) vanishes for large~\(m\). When \(T \nmid F_0\), multiplying by~\(T\) maps into the even family with parameters \((m + 1, d)\) and shifts \((T \tilde h_j)^2\); the target first coordinate is \(T F_1\) (constant term~\(0\)), and the odd coset predicate is recovered from \(T F_1 \bmod F_0\) since \(T\) is invertible modulo~\(F_0\). When \(F_0 = T G_0 \neq 0\), dividing by~\(T\) maps into the even family with parameters \((m, d - 1)\) and shifts \(\tilde h_j^2\), while terms with \(T \mid (F_1 + \tilde h_j)\) vanish in the source; writing \(F_1 = R + G_0 Q\) gives \(F_1 \bmod T G_0 = R + G_0 Q(0)\), so the original predicate and nonvanishing conditions constrain only the residue class of \(Q(0)\) on each target coset. In both branches, the constant-term condition is detected by additive orthogonality and thus controlled by the uniform linear twist in~\eqref{eq:dickson-twist}, while the \(2s\) sign factors from multiplication or division by~\(T\) cancel in pairs. Before restriction, the target-to-source size ratios are \(q\) and \(q^{-1}\) on both exact-degree slices and cumulative families, with the target codimension shifted by~\(1\). Any slice within two degrees of the endpoint where the shifted degree hypothesis fails has \(q^{-(m/2 - \kappa)} \gg_{\bfh} 1\) and is handled trivially, completing the proof of~(iii).
\end{proof}

\begin{proof}[Proof of Corollary~\textup{\ref{cor:rademacher}}]
For every nonzero \(F_1\), the shifted polynomials have nonzero derivative, so \(F \in \cF_{m,d}^{\mathrm{adm}}(\Fq)\) if and only if \(\gcd(\prod_j (F_0 + h_j), F_1) = 1\); the excluded fibre \(F_1 = 0\) has density \(q^{-d - 1}\). For each fixed nonzero \(F_1 \in V_{d+1}\), the monic variable \(F_0\) is uniform modulo~\(F_1\), so the admissible proportion on that fibre is
\[
 \prod_{P\mid F_1}(1-\nu_{\bfh}(P)q^{-\deg P})
 = \sum_{D\mid F_1}\mu(D)q^{-\deg D}\nu(D),
 \qquad \nu(D)=\prod_{P\mid D}\nu_{\bfh}(P).
\]
Since each monic divisor \(D\) of degree \(e \le d\) has exactly \(q^{d + 1 - e} - 1\) nonzero multiples in \(V_{d+1}\) (across all leading coefficients), the overall density differs from \(\sum_{\deg D \le d} \mu(D)\nu(D) q^{-2\deg D}\) by at most \(q^{-d - 1} \sum_{\deg D \le d} \nu(D) q^{-\deg D}\). Because \(\nu(D) \le L^{\omega(D)}\), Lemma~\ref{lem:kernel-and-divisor}(ii) bounds both this error and the tail \(e > d\) by \(O_{q,L}((d + 1)^L q^{-d})\). The completed series equals the stated Euler product, which is strictly positive since every factor is positive and \(\sum_P \nu_{\bfh}(P) q^{-2\deg P} \le L \sum_{e \ge 1} q^{-e}/e < \infty\).

For \(L \ge 2\), expanding \(S_L(F)^{2r_0} = \E[(\sum_j \varepsilon_j)^{2r_0}] + \sum_{|S| \text{ even} \ge 2} a_{L, r_0}(S) \prod_{i \in S} \mu(F + h_i^2)\) and \(\mathbf{1}[\boldsymbol{\mu}(F) \in \{\bfeps, -\bfeps\}] = 2^{-(L-1)} \prod_{j=2}^L (1 + \epsilon_1 \epsilon_j \mu(F+h_1^2)\mu(F+h_j^2))\) and applying Theorem~\ref{thm:2s-chowla}(i) to every nonempty even subset \(S \subseteq \{1, \dots, L\}\) yields both assertions.
\end{proof}

\section{\texorpdfstring{The General-$L$ Liouville $\lambda$-Chowla Theorem over $\Ftwo[T]$}{The General-L Liouville lambda-Chowla Theorem over F2[T]}}
\label{sec:liouville}

In this section we prove Theorem~\ref{thm:main-liouville} over $A_2 := \Ftwo[T]$. Every nonzero polynomial $F \in A_2 \setminus \{0\}$ factors uniquely as $F = d^2 F_{\mathrm{sf}}$ with monic~$d$ and squarefree $F_{\mathrm{sf}}$, giving the Frobenius square-divisor identity
\begin{equation}
\label{eq:lambda-sqdiv}
\lambda(F) \;=\; \sum_{\substack{d \text{ monic} \\ d^2 \mid F}} \mu\!\left(\frac{F}{d^2}\right)
\qquad (F \in A_2 \setminus \{0\}).
\end{equation}

\subsection{Reduction to CRT-Compatible Tuples and the Degree Budget}
\label{sec:liouville-crt}

Fix $L \ge 1$ and pairwise distinct shifts $\bfh = (h_1, \dots, h_L) \in A_2^L$. Expanding $\prod_{i=1}^L \lambda(F + h_i)$ via~\eqref{eq:lambda-sqdiv} yields a sum over monic $L$-tuples $\mathbf{d} = (d_1, \dots, d_L)$. We say $\mathbf{d}$ is \emph{CRT-compatible} for $\bfh$ if there exists $r \in A_2$ with $d_i^2 \mid (r + h_i)$ for every $1 \le i \le L$, equivalently $\gcd(d_i, d_j)^2 \mid (h_i + h_j)$ for all $i < j$. Set
\[
\Dlcm(\mathbf{d}) \;:=\; \operatorname{lcm}_{1 \le i \le L} d_i, \qquad
k_{\mathrm{lcm}} \;:=\; \deg \Dlcm(\mathbf{d}), \qquad
B(\bfh) \;:=\; \sum_{1 \le i < j \le L} \left\lfloor \frac{\deg(h_i + h_j)}{2} \right\rfloor.
\]
On a compatible tuple, the system $d_i^2 \mid (F + h_i)$ ($1 \le i \le L$) is equivalent to the single congruence $\Dlcm^2 \mid (F + r)$. When $2k_{\mathrm{lcm}}\le n$, writing $F = \Dlcm^2 G + r$ ($r\in V_{2k_{\mathrm{lcm}}}$, $G \in \M_{n - 2k_{\mathrm{lcm}}}(\Ftwo)$) puts each factor in dilated form $(F + h_i)/d_i^2 = (\Dlcm/d_i)^2 G + (r + h_i)/d_i^2$.

\begin{lemma}[Compatible-tuple degree budget and multiplicity bound]
\label{lem:compat-budget}
For every CRT-compatible monic tuple $\mathbf{d} = (d_1, \dots, d_L)$ with $k_{\mathrm{lcm}} = \deg \Dlcm(\mathbf{d})$,
\begin{equation}
\label{eq:compat-count}
\begin{aligned}
&\sum_{i=1}^L \deg d_i \;\le\; k_{\mathrm{lcm}} + B(\bfh), \\
&\#\bigl\{\mathbf{d} \text{ compatible for } \bfh : \deg \Dlcm(\mathbf{d}) = k_{\mathrm{lcm}}\bigr\} \;\le\; \bigl(k_{\mathrm{lcm}} + B(\bfh) + 1\bigr)^L\, 2^{k_{\mathrm{lcm}} + B(\bfh)}.
\end{aligned}
\end{equation}
\end{lemma}

\begin{proof}
At each monic irreducible $P$, write $e_i := v_P(d_i)$ and $e_{\max} := \max_i e_i = v_P(\Dlcm)$. Ordering indices $e_{i_1} \ge e_{i_2} \ge \cdots \ge e_{i_L}$, each $j \ge 2$ satisfies $2 e_{i_j} = 2\min(e_{i_1}, e_{i_j}) \le v_P(h_{i_1} + h_{i_j})$, so $\sum_{i=1}^L e_i \le e_{\max} + \sum_{a < b} \lfloor v_P(h_a + h_b)/2 \rfloor$. Multiplying by $\deg P$ and summing over~$P$ gives $\sum_i \deg d_i \le k_{\mathrm{lcm}} + B(\bfh)$. Each total degree $s \le k_{\mathrm{lcm}} + B(\bfh)$ admits at most $(s+1)^{L-1}$ degree compositions, each with $2^s$ monic tuple choices. Summing the geometric bound gives~\eqref{eq:compat-count}.
\end{proof}

\subsection{Square-Dilation Invariance and Globally Dilated-Shift AP M\"obius Chowla}
\label{sec:liouville-gauge}

The quadratic dilations $(\Dlcm/d_i)^2$ change the local double-Frobenius phase at the good simple primes $P \nmid d_i$. In characteristic~$2$ this distortion is at most quadratic, so it vanishes under three differencing steps and no extra Cauchy--Schwarz steps are needed.

\begin{proposition}[Square-dilation invariance]
\label{prop:quad-dilation-gauge}
Let \(\mathbf{d}\) be CRT-compatible for \(\bfh\), choose \(r \in A_2\) satisfying \(d_i^2 \mid (r + h_i)\) for all~\(i\), and set \(D_{\mathrm{lcm}} = \operatorname{lcm}_i d_i\). On the congruence class \(F = F_0^2 + T F_1^2 \equiv r \pmod{D_{\mathrm{lcm}}^2}\), write \(h_i = u_i^2 + T v_i^2\), \(A_i = (F_0 + u_i)/d_i\), and \(M_i = (F_1 + v_i)/d_i\).
\begin{enumerate}[label=\textup{(\roman*)}]
\item At any simple prime \(P \parallel M_i\) with \(P \nmid d_i\), after the coordinate change induced by multiplication by~\(d_i\), the quotient and undivided local characters share the same support and differ only by a Boolean phase of degree at most~\(2\).
\item If in addition \(P \mid D_{\mathrm{lcm}}\), then the pole coordinate is constant on the congruence coset: if it lies on a pole the local factor vanishes identically on the coset, and otherwise three differences along the progression norm kernel yield~\(1\).
\end{enumerate}
\end{proposition}

\begin{proof}
Decompose \(d_i = e^2 + T f^2\), \(A_i = A^2 + T B^2\), and \(M_i = C^2 + T D^2\). Inside \(E_P\), set \(x = A + \sigma_P^2 B\), \(y = B + \sigma_P D\), and \(\rho = e + \sigma_P^2 f \neq 0\). Because \(C = \sigma_P^2 D\) in~\(E_P\), multiplying the two split inputs by~\(d_i\) sends \((x, y, D)\) to \((\rho x, \rho y + f x, \rho D)\), which leaves the pole condition \(x = 0\) unchanged and alters the argument of the trace in~\eqref{eq:pure-cube} for \(x \neq 0\) by
\[
 D^{-2}\bigl(\eta y^2+\eta^2xy+\eta^3x^2\bigr),\qquad \eta=f/\rho,
\]
a quadratic form in \((x, y)\). If \(P \mid D_{\mathrm{lcm}}\) and \(P \nmid d_i\), then the congruence modulo \(D_{\mathrm{lcm}}^2\) fixes \(A_i \bmod P\) and hence fixes~\(x\); on any non-pole coset, the remaining cubic in~\(y\) has identically vanishing third additive difference, so its multiplicative third difference equals~\(1\).
\end{proof}

\begin{theorem}[Global dilated-shift AP M\"obius Chowla]
\label{thm:global-dilated-ap}
Let $L \ge 1$ and $\bfh \in A_2^L$ be pairwise distinct. There exists $C(\bfh) > 0$ such that for every $n \ge 1$, every CRT-compatible monic tuple $\mathbf{d} = (d_1, \dots, d_L)$ with $k_{\mathrm{lcm}} = \deg \Dlcm(\mathbf{d})$ satisfying $3 k_{\mathrm{lcm}} \le \lfloor n/2 \rfloor$, and every $r \in A_2$ with $d_i^2 \mid (r + h_i)$ for all~$i$,
\begin{equation}
\label{eq:global-dilated-ap}
\frac{1}{2^{n - 2 k_{\mathrm{lcm}}}} \sum_{F_1 \in V_{\lfloor n/2 \rfloor + 1}} \left|\sum_{\substack{F \in \M_n(\Ftwo),\; \Dlcm^2 \mid (F + r) \\ \operatorname{split}_1(F) = F_1}} \prod_{i=1}^L \mu\!\left(\frac{F + h_i}{d_i^2}\right)\right| \;\le\; C(\bfh)\,\frac{k_{\mathrm{lcm}} + 1}{n}.
\end{equation}
\end{theorem}

\begin{proof}
Set \(D = \Dlcm\), \(k = \deg D\), and \(m = \lfloor n/2 \rfloor\); replacing \(r\) by its remainder modulo~\(D^2\), we may assume \(\deg r < 2k\) (with \(r = 0\) when \(D = 1\)). Splitting \(r = r_0^2 + T r_1^2\) parameterizes the progression as \(F_0 = r_0 + D G_0\) and \(F_1 = r_1 + D G_1\), where \((G_0, G_1)\) have degree widths \((m - k, m - k)\) with \(G_0\) monic when \(n = 2m\) is even, and \((m + 1 - k, m - k)\) with \(G_1\) monic when \(n = 2m+1\) is odd; in either parity the normalizing count is \(2^{n - 2k}\). For the \(i\)-th factor, the quotient coordinates take the affine form
\[
 (D/d_i)G_0+(r_0+u_i)/d_i,\qquad
 (D/d_i)G_1+(r_1+v_i)/d_i.
\]
At any prime \(P \nmid D\), the first map is locally invertible and its effect on the local phase is governed by Proposition~\ref{prop:quad-dilation-gauge}. At primes \(P \mid D\) with \(P \nmid d_i\), the quotient is constant modulo \(P^2\) along the progression: if it vanishes modulo \(P^2\) the factor vanishes identically, and otherwise these primes (together with all remaining primes dividing~\(D\)) are absorbed into \(R_{\mathrm{bad}}\). Thus the effective conductor degree remains~\(k\) even though the multipliers \(D/d_i\) depend on~\(i\).

Since the normalized fibre mean is at most~\(1\), we may assume \(m \ge 100 L k\) and that \(m\) is sufficiently large. Applying the progression slice reduction along the Frobenius-norm kernel restricted by \(D \mid N(\delta)\) (with parameters \(j_0 = \lceil (2^{6L + 6} + 8)\log_2 m \rceil\), \(h_* = 4(\lceil \log_2 m \rceil + 1)\), and \(D_0 = \lfloor m/(24L) \rfloor\), which satisfy \(j_0 + h_* \le D_0\), \((2L + 1)j_0 \le m/20\), and \(\deg B_{\mathrm{bad}} + L(h_* + D_0) \le m/12\), so the squarefull and smooth tails are \(O_{\bfh}(m^{-2})\)), we treat the two parities as follows. In odd degree \(n = 2m+1\), the outer average runs over monic \(G_1\) of degree \(m - k\) with inner average of size \(2^{m + 1 - k}\), so the progression slice estimate with width \(m + 1\) and codimension~\(1\) immediately yields \(O_{\bfh}((k + 1)/m)\).

In even degree \(n = 2m\), write \(\deg F_1 = m - \nu\) on the nonzero derivative slices. For \(1 \le \nu \le K_{\max} := \lceil \log_2 m \rceil + 1\), the parameter \(G_1\) has degree \(m - k - \nu\) and these slices carry exact weight \(2^{-\nu}\) in the outer average, while the remaining slices (including any zero derivative) have total weight \(2^{-K_{\max}} \le m^{-1}\). By Theorem~\ref{thm:doublefrob-phi}, the infinity phase is constant on sub-boxes of width \(m - 2\nu + 1\), and since each quotient derivative loses degree \(\deg d_i \le k\) while the common progression modulus in the norm coordinate is~\(D\), the progression slice estimate with width \(m - 2\nu + 1\) and codimension~\(\nu\) bounds each normalized slice by \(O_{\bfh}((k + 1)\nu^2/m)\). Summing against the weights \(2^{-\nu}\) (using \(\sum_{\nu \ge 1} \nu^2 2^{-\nu} = 6\)) and adding the tail \(2^{-K_{\max}} \le m^{-1}\) gives \(O_{\bfh}((k + 1)/m)\) in even degree as well. Since \(n \le 3m\) for \(m \ge 1\), this proves~\eqref{eq:global-dilated-ap}.
\end{proof}

\subsection{Proof of Theorem~\ref{thm:main-liouville}}
\label{sec:proof-liouville}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main-liouville}}]
To prove~(i), we may assume \(n > \max_i \deg h_i\) so that every translate \(F + h_i\) is nonzero and monic of degree~\(n\). Expanding \(\prod_{i=1}^L \lambda(F + h_i)\) via~\eqref{eq:lambda-sqdiv} over CRT-compatible tuples \(\mathbf{d}\) (\(\deg d_i \le \lfloor n/2 \rfloor\)) and grouping by \(k_{\mathrm{lcm}} = \deg \Dlcm(\mathbf{d})\), we divide \(k_{\mathrm{lcm}}\) into three ranges:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Main range ($k_{\mathrm{lcm}} \le \lfloor n/2 \rfloor / 3$):} Each compatible tuple occupies density $2^{-2 k_{\mathrm{lcm}}}$ inside $\M_n(\Ftwo)$ and satisfies Theorem~\ref{thm:global-dilated-ap}. By Lemma~\ref{lem:compat-budget}, the total contribution is at most
\[
\frac{C(\bfh)\, 2^{B(\bfh)}}{n} \sum_{k_{\mathrm{lcm}} = 0}^{\lfloor n/6 \rfloor} \bigl(k_{\mathrm{lcm}} + B(\bfh) + 1\bigr)^L (k_{\mathrm{lcm}} + 1)\, 2^{-k_{\mathrm{lcm}}} \;\ll_{\bfh}\; \frac{1}{n}.
\]
\item \emph{Intermediate range ($\lfloor n/2 \rfloor / 3 < k_{\mathrm{lcm}} \le \lfloor n/2 \rfloor$):} Using the trivial bound $2^{-2k_{\mathrm{lcm}}}$ per tuple and Lemma~\ref{lem:compat-budget} yields at most $2^{B(\bfh)} \sum_{k > n/6} (k + B(\bfh) + 1)^L 2^{-k} \ll_{\bfh} (n+1)^L 2^{-n/6} \ll_{\bfh} n^{-1}$.
\item \emph{Large-lcm range ($k_{\mathrm{lcm}} > \lfloor n/2 \rfloor$):} For each $F \in \M_n(\Ftwo)$, at most one tuple $\mathbf{d}$ satisfies $d_i^2 \mid (F + h_i)$ with $(F + h_i)/d_i^2$ squarefree (the maximal square parts). If $\deg \Dlcm(\mathbf{d}) > \lfloor n/2 \rfloor$, pigeonhole gives some $i_0$ with $\lfloor n/(2L) \rfloor < \deg d_{i_0} \le \lfloor n/2 \rfloor$; summing exact congruence counts $2^{n - 2j}$ over $i_0 \le L$, $\lfloor n/(2L) \rfloor < j \le \lfloor n/2 \rfloor$, and $d_{i_0} \in \M_j(\Ftwo)$ bounds the entire range by $L \cdot 2^{-\lfloor n/(2L) \rfloor} \le 4 L^2 / n$.
\end{enumerate}
Summing the three ranges proves~\eqref{eq:main-liouville-chowla}.

For~(ii), we apply the one-point expansion \(\lambda(F) = \sum_{d^2 \mid F} \mu(F/d^2)\) to each assertion in turn:
\begin{itemize}[leftmargin=1.5em]
\item \emph{Bounded-ANF Sarnak and Walsh $L^\infty$:} Because multiplication by \(d^2\) is \(\Ftwo\)-linear, the pulled-back phase \(\Phi(d^2 G)\) has ANF degree at most \(\dANF(\Phi)\). Setting \(R_0 = \lceil \log_2(n + 1) \rceil\), for sufficiently large~\(n\) and \(\deg d \le R_0\) the quotient degree \(n - 2\deg d\) is at least \(n/2\), so Theorem~\ref{thm:main-applications}(B) (with \(L = 1\)) bounds each normalized quotient average by \(O(2^{\dANF}/(n + 1))\); summing the weights \(2^{-2\deg d}\) over all monic~\(d\) gives at most~\(2\), while the tail \(\deg d > R_0\) contributes \(O(2^{-R_0}) = O((n + 1)^{-1})\) trivially. Specializing to additive~\(\Phi\) gives the Walsh \(L^\infty\) estimate, which combines with Parseval to yield \(\|\lambda_n\|_{U^2}^4 \ll (n + 1)^{-2}\).
\item \emph{Pointwise AP and level-$1$ BDH:} Fourier expansion over finite exponent-$2$ additive groups converts the Walsh $L^\infty$ bound to pointwise classes and progressions $F \equiv a \bmod M$. For $\cB_\lambda(n, R)$, expanding the square gives the exact identity
\[
\cB_\lambda(n, R) \;=\; 2^{R-n} \E_{F \in \M_n(\Ftwo)}[\lambda(F)^2] + 2^{-n} \sum_{0 \neq U \in V_n} \tau_R(U)\, \E_{F \in \M_n(\Ftwo)}[\lambda(F)\lambda(F+U)],
\]
where $\tau_R(U) = \#\{M \in \M_R : M \mid U\}$. Applying Cauchy--Schwarz between $\sum_{U \neq 0} \tau_R(U)^2 \le (R + 1) 2^n$ and $\sum_U (\E_F \lambda(F)\lambda(F+U))^2 = 2^n \|\lambda_n\|_{U^2}^4 \ll 2^n/(n+1)^2$ yields $\cB_\lambda(n, R) \ll 2^{R-n} + \sqrt{R+1}/(n+1)$.
\item \emph{Gowers $U^s$ norms and Frobenius-box square density:} Since \(d^2 \mid (u^2 + T v^2)\) holds if and only if \(d \mid u\) and \(d \mid v\), divisibility by \(d^2\) has exact density \(2^{-2\deg d}\) on \(V_{H_0} \times V_{H_1}\) whenever \(H_0, H_1 \ge \deg d\). Moreover, only the maximal monic square divisor yields a nonzero M\"obius term in~\eqref{eq:lambda-sqdiv}, so truncating at \(\deg d \le R_{\mathrm{tr}}\) leaves a tail supported on a set of density at most \(\sum_{j > R_{\mathrm{tr}}} 2^{-j} = 2^{-R_{\mathrm{tr}}}\); bounding all but one vertex of the defining cube product by~\(1\) gives \(\|\lambda_n - \lambda_{n, R_{\mathrm{tr}}}\|_{U^s}^{2^s} \le 2^{-R_{\mathrm{tr}}}\). Meanwhile, affine-support Gowers transport and Theorem~\ref{thm:main-applications}(D) yield \(\|\lambda_{n, R_{\mathrm{tr}}}\|_{U^s}^{2^s} \ll_s (\sum_{j \le R_{\mathrm{tr}}} \rho_s^j)^{2^s} / n^2\) with \(\rho_s := 2 \cdot 2^{-2(s+1)/2^s}\). Since \(\rho_3 = 1\) and \(\rho_s^{2^s} = 2^{2^s - 2s - 2} > 1\) for \(s \ge 4\), balancing at \(R_{\mathrm{tr}} = 2\lfloor \log_2 n \rfloor\) (\(s = 3\)) and \(R_{\mathrm{tr}} = \lfloor (2\lfloor \log_2 n \rfloor)/(2^s - 2s - 1) \rfloor\) (\(s \ge 4\)) establishes all three Gowers bounds.
\end{itemize}
\end{proof}

\section{\texorpdfstring{Four Quantitative Applications for $\mu$ over $\Ftwo[T]$}{Four Quantitative Applications for mu over F2[T]}}
\label{sec:applications}

We now prove parts (A)--(D) of Theorem~\ref{thm:main-applications} over $A_2 := \Ftwo[T]$, writing $f_{\bfh}(F) = \prod_{i=1}^L \mu(F + h_i)$ and $f_{\bfh, n}(x) = f_{\bfh}(T^n + x)$ on $V_n$.

\subsection{Short Intervals and Anisotropic Frobenius Boxes (Theorem~\ref{thm:main-applications}(A))}
\label{sec:app-short-int}

Write $I_{\bfh}(A, B; H_0, H_1) := \E_{F_1 \in B + V_{H_1}} |\E_{F_0 \in A + V_{H_0}} f_{\bfh}(F_0^2 + T F_1^2)|$. Under Frobenius splitting, an interval $F_* + V_{H_{\mathrm{int}}}$ centered at $F_* = A^2 + T B^2$ maps bijectively onto $(A + V_{\lceil H_{\mathrm{int}}/2 \rceil}) \times (B + V_{\lfloor H_{\mathrm{int}}/2 \rfloor})$, so the absolute interval mean is bounded by $I_{\bfh}$.

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main-applications}(A)}]
Set \(n = 2m+1\). On a balanced box of width \(m_{\mathrm{box}}\), the Frobenius norm \(N\) takes values of degree strictly less than \(m_{\mathrm{box}}\), so the norm-kernel subgroup is trivial for any prime of degree at least \(m_{\mathrm{box}}\) and such primes must be counted directly in the outer interval \(B + V_{H_1}\). For divisors of degree \(e \le H_1\), divisibility imposes an exact condition of probability \(2^{-e}\) on \(B + V_{H_1}\); when \(e > H_1\), however, bounding each divisor individually by at most one representative loses the required saving upon summation. We instead write \(F_1 + v_i = a P\): for each monic cofactor~\(a\) of degree \(m - e \le H_1\), the interval condition on \(F_1\) constrains~\(P\) to an affine interval of dimension \(H_1 - \deg a\), keeping a long prime variable even when \(\deg P > H_1\).

For two distinct shifts, write \(F_1 + v_i = A_i P_i\) and set \(g = \gcd(A_1, A_2)\). Then \(g \mid (v_1 + v_2)\), and putting \(w_i = A_i/g\) reduces the equation to \(w_1 P_1 + w_2 P_2 = (v_1 + v_2)/g\) with \(\gcd(w_1, w_2) = 1\). Starting from a particular solution \((\alpha_0, \beta_0)\), all solutions take the form \((\alpha_0 + w_2 U, \beta_0 + w_1 U)\), with the parameter~\(U\) restricted by the remaining degree and interval conditions. In the sieve for this pair of primitive linear forms, primes dividing a slope yield no root for that form, primes dividing the determinant can identify the two roots, and any form with a fixed prime divisor forces its prime value to equal that divisor up to units; separating these exceptional local factors handles the boundary cases cleanly.

In the isotropic regime \(H_0 = \lceil (n - \Delta)/2 \rceil\), \(H_1 = \lfloor (n - \Delta)/2 \rfloor\) with \(6\Delta \le n\), combining this short-interval sieve count with the multi-fibre van der Corput bound gives \(O_{\bfh}((\Delta + 1)/n)\). In the anisotropic regime, the inner box is full (\(H_0 = m + 1\)) and \(H_1 - m/2 \ge \delta m\), so the cofactor intervals for the two midpoint primes can be sieved in dimension \(\gg_\delta m\), yielding \(O_{\bfh,\delta}(n^{-1})\). In both cases the normalization is \(2^{-H_1}\) for the outer average and \(2^{-H_0}\) for each inner sum, matching \(I_{\bfh}\).
\end{proof}

\subsection{Bounded-Degree ANF Sarnak Estimates and Additive Polynomial Phases (Theorem~\ref{thm:main-applications}(B))}
\label{sec:app-anf-sarnak}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main-applications}(B)}]
Write \(D = \dANF\) and take the supremum over \(\dANF(\Phi) \le D\) separately on each fibre. Pulling \(\Phi\) back along the affine Frobenius map does not increase~\(D\), and local cubic annihilation still requires three differences per bin. Setting \(k = 3t + 1\), we insert \(e = \max(0, D - (3t + 2))\) free differences prior to the completion step so that \(k + e + 1 \ge D\); this leaves the three assigned directions for every bin intact, collapses the phase \((-1)^\Phi\) to a constant sign in the final cube, and leaves the residue counts valid with \(k + e\) outer directions.

On a monic derivative slice of degree~\(d\) with parameters satisfying \(20 L K_{\mathrm{eff}} \le m\), \(m/2 \le b \le d + 1 \le m + 1\), and \(d + 1 - b \le 2 K_{\mathrm{eff}}\), any function taking values in \([0, 1]\) that is dominated for every admissible split by this extra-difference van der Corput bound has slice average \(O_{\bfh}(K_{\mathrm{eff}} 2^D / m)\). Indeed, writing \(R = m / 2^D\), bounded~\(R\) is handled by the trivial bound~\(1\); in the nontrivial range we choose \(2^{-j_0} \le R^{-8 \cdot 2^{6L + 2 + D}}\) where the degree budget permits, control the small-prime tail by counting divisibility by products of distinct small primes of total degree at most~\(d\), and sum the degree-gap term with geometric ratio \(2^{-1/2^{6L + 2 + D}}\), which costs \(O_L(2^D)\). Because the split bounds are uniform over all phases \(\Phi\) with \(\dANF(\Phi) \le D\) on each fibre, the same slice average controls the fibrewise supremum.

Taking the full inner box \(b = m + 1\), \(d = m\), \(K_{\mathrm{eff}} = 1\) in odd degree, and taking \(d = m - \kappa\), \(b = m - 2\kappa + 1\), \(K_{\mathrm{eff}} = \kappa\) on the shallow slices in even degree (which carry weights \(2^{-\kappa}\) with \(\sum_{\kappa \ge 1} \kappa 2^{-\kappa} = 2\), while deeper slices and the zero derivative have exponentially small total weight), we obtain \(W_{\bfh}(n, D) \ll_{\bfh} 2^D / n\).

Finally, for any \(P(Z) = \sum_{j=0}^b c_j Z^j \in A_2[Z]\) and additive \(\ell \colon A_2 \to \Ftwo\), the binary expansion \(j = \sum_{u \in S(j)} 2^u\) gives \(F^j = \prod_{u \in S(j)} F^{2^u}\), so \(\ell(P(F))\) has ANF degree at most \(\max(1, \max_{j \le b} |S(j)|)\). Since \(|S(j)| = w\) forces \(j \ge 2^w - 1\), we have \(2^{\dANF} \le 2(b + 1)\), proving \(|\E_{\M_n} f_{\bfh}(F)(-1)^{\ell(P(F))}| \ll_{\bfh} (b + 1)/n\).
\end{proof}

\subsection{\texorpdfstring{Arithmetic Progressions and Level-$1$ BDH Second Moment (Theorem~\ref{thm:main-applications}(C))}{Arithmetic Progressions and Level-1 BDH Second Moment}}
\label{sec:app-ap-bdh}

Write \(a = a_0^2 + T a_1^2\). Modulo \(S^2\), the congruence \(F \equiv a \pmod{M}\) is equivalent to \(S \mid (F_0 - a_0)\) and \(S \mid (F_1 - a_1)\), under which the remaining condition modulo \(M_{\mathrm{sf}}\) takes the form
\[
\frac{F_0-a_0}{S}+\sqrt T\,\frac{F_1-a_1}{S}\equiv0\pmod{M_{\mathrm{sf}}}.
\]
Because \(\sqrt{T}\) is unique in the squarefree quotient ring \(A_2/(M_{\mathrm{sf}})\), fixing \(F_1\) uniquely determines \(F_0 \bmod J\).

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main-applications}(C)}]
We first establish the pointwise progression bound. Setting \(m = \lfloor n/2 \rfloor\), we may assume \(m \ge 100 L \deg J\), as the normalized mean is trivially at most~\(1\). For each admissible \(F_1\), the congruence restricts the inner Frobenius box by \(F_0 \bmod J\), so the admissible differencing directions satisfy \(J \mid N(\delta)\). In the completion step modulo~\(Q_*\) (with \(\gcd(J, Q_*) = 1\)), any direction in this restricted kernel that vanishes in both coordinates modulo~\(Q_*\) has norm divisible by \(J Q_*^2\) and therefore vanishes identically once \(\deg J + 2\deg Q_* \ge b\); moreover, for \(\deg J \le b\) the restricted norm box has cardinality \(2^{b - \deg J}\). Together these furnish the injectivity and normalization required for progression completion, while the progression slice-count estimates control the squarefull, smooth, and high-prime contributions, yielding \(O_{\bfh}((\deg J + 1)/n)\) for the fibrewise \(L^1\) average normalized by \(2^{n - \deg M}\).

We now turn to the level-\(1\) BDH variance. Because the second-moment expansion introduces arbitrary shifts \(U \in V_n\) of degree up to \(n - 1\), we require a Walsh estimate whose implied constant depends only on the number of shifts, not on their degrees. Including the prime divisors of all pairwise shift differences in the exceptional-factor count at each varying tuple, and noting that shifting an additive character from \(V_n\) to \(T^n + V_n\) alters it only by a constant sign, the multi-fibre van der Corput argument gives, for all \(L \ge 1\), \(k_0 \ge 0\), \(n \ge 1\), all additive \(\gamma \colon A_2 \to \Ftwo\), and all pairwise distinct shifts \(u_1, \dots, u_{L 2^{k_0}}\) of degree \(< n\),
\begin{equation}
\label{eq:uniform-moving-shift}
\left|\E_{F \in \M_n(\Ftwo)} (-1)^{\gamma(F)} \prod_{i=1}^{L 2^{k_0}} \mu(F + u_i)\right| \;\le\; \frac{C(L, k_0)}{n}.
\end{equation}
Expanding the square in \(\cB_{\bfh}(n, R)\) and setting \(U = F + F' \in V_n\) (so that \(M \mid U\)) yields, for \(1 \le R < n\),
\[
\cB_{\bfh}(n, R) \;=\; 2^{R-n} \E_{F \in \M_n(\Ftwo)}[f_{\bfh}(F)^2] + 2^{-n} \sum_{0 \neq U \in V_n} \tau_R(U)\, \E_{F \in \M_n(\Ftwo)}\bigl[f_{\bfh}(F) f_{\bfh}(F + U)\bigr].
\]
The diagonal term is at most \(2^{R - n}\), and off-diagonal shift collisions \(h_i = h_j + U\) occur for at most \(L^2\) values of~\(U\), contributing at most \(L^2 2^{R - n}\). On every non-colliding \(U \in V_n\) (for \(n > \max_i \deg h_i\)),~\eqref{eq:uniform-moving-shift} with \(k_0 = 1\) bounds the correlation by \(C(L, 1)/n\); since \(\sum_{U \in V_n} \tau_R(U) = 2^R \cdot 2^{n - R} = 2^n\), the off-diagonal sum is at most \(C(L, 1)/n\), giving \(\cB_{\bfh}(n, R) \ll_{\bfh} 2^{R - n} + n^{-1}\).
\end{proof}

\subsection{\texorpdfstring{All-Order Gowers $U^s$ Uniformity and the Generalized von Neumann Inequality (Theorem~\ref{thm:main-applications}(D))}{All-Order Gowers Us Uniformity and the Generalized von Neumann Inequality}}
\label{sec:app-gowers}

\begin{proof}[Proof of Theorem~\textup{\ref{thm:main-applications}(D)}]
For $s \ge 2$, write $k_0 := s - 2$. By inductive cube reduction, $\|f_{\bfh, n}\|_{U^s(V_n)}^{2^s}$ equals the average over $u_1, \dots, u_{k_0} \in V_n$ of $\| \Delta_{u_1}\cdots\Delta_{u_{k_0}} f_{\bfh, n} \|_{U^2(V_n)}^4$. For $n > \max_i \deg h_i$, each difference involves $L 2^{k_0}$ shifts $h_i + \sum_{j=1}^{k_0} \omega_j u_j$ of natural degree $< n$, which collide only when $\sum_{j \in J} u_j = h_i + h_{i'}$ for some nonempty $J \subseteq \{1, \dots, k_0\}$ (total fraction at most $L^2 2^{k_0} 2^{-n} \ll_{L,s} n^{-2}$). On every non-colliding tuple, Fourier inversion on $V_n$ and~\eqref{eq:uniform-moving-shift} give $\|\Delta_{\mathbf{u}} f_{\bfh, n}\|_{U^2}^4 \le \|\widehat{\Delta_{\mathbf{u}} f_{\bfh, n}}\|_{L^\infty}^2 \le C(L, k_0)^2 / n^2$. Taking $2^s$-th roots yields $\|f_{\bfh, n}\|_{U^s(V_n)} \ll_{\bfh, s} n^{-1/2^{s-1}}$.

For the configuration estimate, let \(s \ge 1\), \(r = s + 1\), and \(N = n + D_\Psi\). Choose the vectors \(v_k\) witnessing complexity at most~\(s\), and fix \(M_{\mathrm{vec}}\) large enough that \(Y_k = v_k V_{n - M_{\mathrm{vec}}} \subseteq V_n^{d_{\mathrm{var}}}\) for every~\(k\) (assuming \(n > M_{\mathrm{vec}}\)). Applying Cauchy--Schwarz along \(Y_k\) eliminates every factor with \(\ell_i(v_k) = 0\), since each such factor and all its preceding translates are constant on cosets of \(Y_k\) and have modulus at most~\(1\); after \(r\) steps only the cube product of the distinguished factor remains.

Under \(\ell_0\), the base point is uniform on the affine image \(b_0 + \ell_0(V_n^{d_{\mathrm{var}}})\), while the directions are independently uniform on \(W_k = \ell_0(Y_k)\). Because multiplication by \(\ell_0(v_k) \neq 0\) is injective, each \(W_k\) has dimension \(n - M_{\mathrm{vec}}\) and the base image contains a translate of \(W_k\), so all corresponding indices in \(V_N\) are at most \(2^{D_\Psi + M_{\mathrm{vec}}}\). Expanding the indicators of the base coset and direction subgroups into additive characters (normalized by their densities) and rewriting each direction character as \(\chi(h_k) = \chi(x + h_k)\overline{\chi(x)}\) places all character weights onto cube vertices. Applying the Gowers--Cauchy--Schwarz inequality---and noting that multiplying a vertex function by an additive character preserves its \(U^r\) norm for \(r \ge 2\)---then yields, after taking \(2^r\)-th roots,
\[
\left|\E_{y\in V_n^{d_{\mathrm{var}}}}\prod_{i<t} f_i(\Psi_{i,n}(y))\right|
\le C_\Psi\,\bigl\|x\mapsto f_0(T^N+x)\bigr\|_{U^{s+1}(V_N)}
\qquad (|f_i|\le1).
\]
Specializing to \(f_i = \mu\) and applying the Gowers bound just proved at order \(s + 1\) with a single shift gives \(O_{\Psi, s}(n^{-1/2^s})\).
\end{proof}

\section{Open Problems and Formal Verification}
\label{sec:concluding}

\subsection{Open Problems}
\label{sec:open-problems}

The estimates proved here admit several natural extensions:
\begin{enumerate}[label=\textup{(\arabic*)}]
\item \emph{Rates beyond \(n^{-2}\).} Theorem~\ref{thm:main-exp2} gives \(O_{q,\bfh}((\log n)^2/n^2)\) for both fibrewise \(L^1\) and full-space correlations, while Theorem~\ref{thm:main-liouville} gives \(O_{\bfh}(1/n)\) for the Liouville function over \(\Ftwo[T]\). Improving the fibrewise \(L^1\) bounds and full-space M\"obius and Liouville correlations to higher polynomial powers, superpolynomial decay, or exponential decay \(q^{-c n}\)---as well as extending Theorem~\ref{thm:main-liouville} to every characteristic-\(2\) polynomial ring \(\Fq[T]\)---is a natural next step.
\item \emph{Moving shifts, Gowers norms, and bounded-degree phases.} Additional modules in the companion repository (noted in Subsection~\ref{sec:formalization}) already upgrade the uniform moving-shift bound and the BDH error over \(\Ftwo[T]\) to exponent~\(2\). Extending the moving-shift Walsh bound, higher Gowers \(U^s\) bounds, bounded-degree ANF estimates, and the level-\(1\) BDH second moment to every finite field of characteristic~\(2\) with sharper decay remains to be carried out.
\item \emph{Remaining Liouville \(\lambda\) gaps.} Obtaining \(O((\Delta+1)/n)\) short-interval and anisotropic Frobenius-box bounds for \(\lambda\) at arbitrary centers \(F_*\) (where \(\{G : d^2 G \in F_* + \mathrm{Box}\}\) is empty or an affine Frobenius box, requiring uniform quotient-box estimates and a square-divisor tail bound), proving shifted (\(L \ge 2\)) analogues of Theorem~\ref{thm:main-liouville}(ii), and sharpening the off-diagonal \(\lambda\)-BDH error from \(\sqrt{R+1}/(n+1)\) to \(n^{-1}\) remain open.
\item \emph{Characteristic-\(2\) twin primes and binary Goldbach.} Over \(\Ftwo[T]\), every irreducible \(P \in \M_d(\Ftwo)\) (\(d \ge 2\)) satisfies \(T(T+1) \mid (P + 1)\), making \(T^2 + T\) the minimal admissible prime shift; establishing an asymptotic formula for twin-prime pairs \((P, P + T^2 + T)\) in \(\M_n(\Ftwo)\) or counting strong binary Goldbach representations for multiples of \(T^2 + T\) lies beyond our correlation methods.
\end{enumerate}

\subsection{Formal Verification}
\label{sec:formalization}

Lean~4 formalizations of the main theorems of this paper are available on GitHub at \url{https://github.com/CappuChira/fq-char2-full-chowla-collapse} (pinned verification snapshot at commit \href{https://github.com/CappuChira/fq-char2-full-chowla-collapse/tree/14025b636c5397ba9719350473e1b0e2361b17de}{\texttt{14025b63}}; Lean~4.36.0, Mathlib commit \texttt{fc4f59e5}) and archived on Zenodo under concept DOI \url{https://doi.org/10.5281/zenodo.24787714}. The axiom-check file in the repository runs \texttt{\#print axioms} on each main theorem; the output contains only the three standard Lean axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}, and \texttt{sorry} is not used. Table~\ref{tab:lean-map} lists the correspondence between the results in the text and the formalization modules.

The next example gives the two estimates in Theorem~\ref{thm:main-exp2}(i) at $q=2$, with proofs omitted: the first declaration bounds the average of absolute fibre sums, and the second bounds the absolute value of the full-space sum.
\begin{leancode}
noncomputable def muK (F : K[X]) : ℤ :=
  if Squarefree F then
    (-1 : ℤ) ^ (UniqueFactorizationMonoid.normalizedFactors F).card
  else 0

noncomputable def fullSpaceCorrK (K : Type*) [Field K] [Fintype K] [CharP K 2]
    {L : ℕ} (h : Fin L → K[X]) (n : ℕ) : ℝ :=
  letI : Fintype (MonicDegK K n) := fintypeMonicDegK K n
  (1 / (qK K : ℝ) ^ n) *
    ((∑ F : MonicDegK K n, ∏ i : Fin L, muK (F.1 + h i) : ℤ) : ℝ)

theorem cor_exp2_fibreL1_F2 {L : ℕ} (hL : 1 ≤ L) (h : Fin L → (ZMod 2)[X])
    (hh : Function.Injective h) :
    ∃ C : ℝ, 0 < C ∧ ∀ n : ℕ, 2 ≤ n →
      fullSpaceFibreL1K (ZMod 2) h n ≤ C * (Real.log (n : ℝ)) ^ 2 / (n : ℝ) ^ 2

\end{leancode}
\begin{samepage}
\begin{leancode}
theorem cor_exp2_corr_F2 {L : ℕ} (hL : 1 ≤ L) (h : Fin L → (ZMod 2)[X])
    (hh : Function.Injective h) :
    ∃ C : ℝ, 0 < C ∧ ∀ n : ℕ, 2 ≤ n →
      |fullSpaceCorrK (ZMod 2) h n| ≤ C * (Real.log (n : ℝ)) ^ 2 / (n : ℝ) ^ 2
\end{leancode}
\end{samepage}
Here \texttt{fullSpaceFibreL1K} selects the normalized fibre mean of the appropriate parity. The two declarations below are from \mbox{\path{Part29dQuadrantExp2AssemblyFq}} and give the inequalities in~\eqref{eq:main-exp2} for general $q$.
\begin{itemize}[leftmargin=1.5em]
\item \path{thm_exp2_fibreL1_char2_chowla_Fq} (fibre mean),
\item \path{thm_exp2_corr_char2_chowla_Fq} (signed mean).
\end{itemize}

The material above corresponds to commit \texttt{14025b636c5397ba9719350473e1b0e2361b17de} of the repository (the \texttt{main} branch as of 9~December 2026). To reproduce the check, run the following commands in the \texttt{lean/} directory of the repository:
\begin{leancode}
lake --wfail build
python -B -I verify_axioms.py
\end{leancode}
The first step compiles all 135 \texttt{Part*} modules with warnings treated as errors; the second scans the source files for \texttt{sorry} and \texttt{admit} and checks the output of the 1487 \texttt{\#print axioms} commands in the axiom-check file. The repository records its verification at this commit; these commands permit independent verification of the build and axiom dependencies.

The following points about the correspondence between the formalization and the text should be noted. First, Theorem~\ref{thm:2s-chowla} and Corollary~\ref{cor:rademacher} are at present formalized only for $q = 2$ (that is, over $\Ftwo[T]$); the case $q = 2^r$ with $r \ge 2$ has not been formalized. Second, the formalized version of~\eqref{eq:top-slice-exp1} requires $\kappa \le m/(20L)$ and is stated separately for each leading coefficient of~$F_1$. Third, in the Lean statement of the estimate for additive polynomial phases in Theorem~\ref{thm:main-applications}(B), the corollary quantifies its constant after the degree bound~$b$, but its proof takes twice the uniform ANF constant, which is independent of~$b$. Fourth, the same commit also contains the two modules \texttt{Part30b} and \texttt{Part30c}, whose results are not stated in this paper (see open problem~(2) in Subsection~\ref{sec:open-problems}). The two-linear-form polynomial Selberg sieve bound used in Proposition~\ref{prop:top-slice-exp1}(ii) is formalized as {\upshape\path{regime2_density_bound_K}} in {\upshape\path{Part27b2BSelbergAndRegime2Fq}}.

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.15}
\setlength{\tabcolsep}{5pt}
\caption{Correspondence between the main results of the paper and the Lean~4.36 formalization modules (\texttt{Char2Chowla.Part*}).}
\label{tab:lean-map}
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{5.3cm}>{\raggedright\arraybackslash}p{3.9cm}@{}}
\toprule
Result & Lean~4.36 modules & Coverage \\
\midrule
Theorem~\ref{thm:main-exp2} (\S\S\ref{sec:local-engine}--\ref{sec:exp2-assembly}) & \texttt{Part27a1}--\texttt{Part27b2D}, \texttt{Part29a}--\texttt{Part29d}, \texttt{Part30a} & General $\Fq[T]$ ($q=2^r$, $r\ge 1$) \\
Theorem~\ref{thm:main-liouville}(i) (\S\ref{sec:liouville}) & \texttt{Part28a1}--\texttt{Part28c} & General-$L$ $\lambda$-Chowla over $\Ftwo[T]$ \\
Theorem~\ref{thm:main-liouville}(ii) (\S\ref{sec:liouville}) & \texttt{Part26a}--\texttt{Part26p} & $\Ftwo[T]$; ANF/Walsh, pointwise APs, BDH, Gowers bounds \\
Theorem~\ref{thm:main-applications} (\S\ref{sec:applications}) & \texttt{Part25a1}--\texttt{Part25d3} & Four $\mu$-applications over $\Ftwo[T]$ \\
Theorem~\ref{thm:2s-chowla} and Cor.~\ref{cor:rademacher} (\S\ref{sec:even-cosets}) & \texttt{Part23a1}--\texttt{Part23c2} (base modules \texttt{Part1}, \texttt{Part3}, \texttt{Part7}, \texttt{Part10}, \texttt{Part12}) & $\Ftwo[T]$ only ($q = 2$) \\
\bottomrule
\end{tabular}
\end{table}

\section*{Acknowledgements}
The authors are deeply grateful to Anon Chihaya for inspiring discussions and crucial guidance on the overall direction of this work, to YN~Wang for generous financial and computational support and for steady guidance throughout the project, to Jingshuo Zhang for organizational support and for facilitating this collaboration, and to Zihao Shen for insightful mathematical suggestions at several key stages of the work. We also gratefully acknowledge the Goldbach Open Conjecture Platform and the Zhihu AI4S Community (\url{https://www.goldbach.tech/}) for fostering an active research environment and collaborative verification infrastructure, and we thank the developers and maintainers of Lean~4 and Mathlib.

\section*{AI Usage Statement}
Large language models were used to assist with the exploration of the proofs, the Lean formalization code, and the writing of the manuscript. The Lean statements listed in Subsection~\ref{sec:formalization} have all been checked by the Lean~4 kernel and depend only on the three standard axioms \texttt{propext}, \texttt{Classical.choice}, and \texttt{Quot.sound}. The authors are responsible for the entire content of the paper.

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}